\PassOptionsToPackage{hypertexnames=false}{hyperref}
\documentclass[11pt]{article}
\usepackage[notoc,nobackref]{mypaper}
\RequirePackage{amsmath,amsthm,amsfonts,amssymb,mathrsfs}
\newcommand{\F}{\ensuremath{\mathbb{F}}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\dist}{dist}
\newcommand{\cc}[1]{\ensuremath{\mathsf{#1}}}
\usepackage{bookmark}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\pf}{Pf}
\DeclareMathOperator{\diag}{diag}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ee}{\mathbf{e}}
\newcommand{\tr}{^{\mathsf T}}

\title{Minimum-Cost Matching in Catalytic Logspace}
\author{Karthik Gajulapalli}
\hypersetup{pdftitle={Minimum-Cost Matching in Catalytic Logspace},
  pdfauthor={Karthik Gajulapalli},
  pdfsubject={Matching algorithms and catalytic space},
  pdfkeywords={matching, catalytic logspace, Pfaffian, isolation, block lossy coding}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a deterministic polynomial-time catalytic logspace algorithm
that finds minimum-cost perfect matchings and minimum-cost maximum
matchings in general graphs with polynomially bounded integer costs.
It uses $O(\log n)$ ordinary work bits and restores the arbitrary
initial contents of an $O(n\log n)$-bit catalytic tape. This answers
a question of Chakraborty, Datta and Shandilya on whether near-linear
catalytic space suffices for general matching. On graphs with $O(n)$
edges, $O_h(n\log^{(h)}n)$ catalytic bits suffice for every fixed
$h\ge1$, where $\log^{(h)}$ denotes the $h$-fold iterated logarithm.
The algorithm can also produce an $O(n\log n)$-bit certificate of
optimality or infeasibility verifiable in ordinary logspace.

We compute the minimum cost before isolating a matching. In an
auxiliary odd graph, give edge $e$ the monomial $x_e t^{c_e}$,
where $x_e$ is a field element and $c_e$ the cost. Even when every
vertex-deleted Pfaffian is nonzero, cancellation can make the least
exponent $p_v$ after deleting $v$ overestimate the minimum cost.
Give edge $e=ij$ length $c_e+p_i+p_j$. All estimates are
exact if and only if a minimum spanning tree has length $2\sum_v p_v$.
Otherwise, changing one label can lower an estimate, and every minimum
spanning tree contains an edge attaining the largest such decrease.
Once the estimates are exact, the tree determines which edges can be
added together without lowering any minimum cost.

For unweighted matching we give a tight lower bound on the number
of edges that individually admit an improvement in Geelen's theorem.
Within the same time and space bounds as for matching,
we detect negative cycles in undirected graphs and, if there are none,
compute single-source distances. We also give a $\mathsf{TC}^1$
reduction from weighted matching to block lossy coding.
\end{abstract}

\vfill
\noindent\begin{minipage}{\linewidth}
\small
\noindent\rule{\linewidth}{0.4pt}\par\medskip
\noindent\textbf{AI Provenance}\par\smallskip
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.4em}
The mathematical arguments in this paper were developed through extensive dialogue between the authors and AI systems, primarily OpenAI Codex Astra 6.3. OpenAI Codex and Claude also drafted the manuscript, incorporating the authors’ feedback and suggestions over many rounds of revision.

The present version is preliminary. Human review is ongoing, and we plan to prepare a more polished version once that review is complete.
\end{minipage}
\clearpage
\mytableofcontents

\section{Introduction}

Suppose we must solve a problem using only a few bits of free memory, but we may also borrow a much larger memory that is already full of someone else's data. We can overwrite it as we like, provided every bit is back in place when we finish. The data may be incompressible, and there is no room to save a copy. Can the borrowed memory help?

Buhrman, Cleve, Kouck\'y, Loff and Speelman~\cite{BCKLS} introduced \emph{catalytic computation} to formalize this question. They showed that a machine with logarithmic work space and polynomially many borrowed bits can evaluate every logspace-uniform $\cc{TC}^1$ circuit. In particular, a catalytic logspace machine can compute the determinant of an integer matrix. No ordinary logspace algorithm for this problem is known.

For decision problems, Buhrman et al.~\cite{BCKLS} established the inclusions
\[
                         \cc{TC}^1\subseteq\cc{CL}\subseteq\cc{ZPP},
\]
where $\cc{CL}$ denotes catalytic logspace. Which natural problems can we solve in catalytic logspace beyond those already known to be in $\cc{TC}^1$?

\paragraph{Matching as a test case.}
Edmonds~\cite{EdmondsPaths,Edmonds} gave polynomial-time algorithms for matching in general graphs. Randomized parallel algorithms based on the Tutte matrix~\cite{Tutte,Lovasz} put the problem of finding a perfect matching in $\cc{RNC}$~\cite{KUW,MVV}. Fenner, Gurjar and Thierauf~\cite{FGT} gave a quasi-$\cc{NC}$ algorithm for bipartite perfect matching, and Svensson and Tarnawski~\cite{ST} extended it to general graphs. Chatterjee et al.~\cite{CGGRT} recently showed that bipartite matching is in $\cc{NC}$. Whether matching in general graphs is in $\cc{NC}$ remains open.

In catalytic logspace, Agarwala and Mertz~\cite[Theorem 1.1 and Corollary 7.1]{AM} solved minimum-cost maximum matching in bipartite graphs. For general graphs, Chakraborty, Datta, Kusre, Mukhopadhyay and Sinhababu~\cite[Theorems 1.1 and 4.3]{CDKMS} solved \emph{unweighted} maximum matching. Both algorithms run in polynomial time. For minimum-cost perfect matching in planar graphs, Chakraborty, Datta and Shandilya~\cite[Theorem 5.4]{CDS} showed that a catalytic tape of near-linear length suffices.

\begin{enumerate}[label=\textbf{Question \arabic*.},leftmargin=*,labelsep=0.8em,itemsep=0.5em]
\item \emph{Is minimum-cost maximum matching on general graphs in catalytic logspace?}
\item \emph{Does a catalytic tape of near-linear length suffice for matching in general graphs?}
\end{enumerate}

To see the difficulty in the first question, consider perfect matchings with nonnegative integer costs. In the algebraic approach, each perfect matching $M$ contributes a term $t^{c(M)}$ to a generating polynomial, where $c(M)$ is its total cost. Over a field of characteristic two, the coefficient of $t^j$ is the parity of the number of perfect matchings of cost $j$. If the minimum-cost perfect matching is unique, the least exponent with a nonzero coefficient gives its cost. Otherwise all terms of minimum cost may cancel, as Chakraborty et al.\ point out~\cite[pp.~4--5 and Section 4.1]{CDKMS}.

For example, take a four-cycle whose edges cost zero and add its two diagonals, one of cost zero and one of cost one. Two perfect matchings use only cycle edges. The third uses both diagonals. In characteristic two the generating polynomial is
\[
                               1+1+t=t .
\]
The term $t$ still corresponds to a perfect matching, so finding that matching solves the unweighted problem. Its cost is one, however, and the minimum is zero. Multiplying all the input costs by the same positive integer leaves the two optimal matchings tied.

Chakraborty, Datta and Shandilya~\cite[Section 6]{CDS} posed the second question, refining an earlier question of Agarwala and Mertz~\cite[Section 1.3]{AM} about the length of the catalytic tape. Consider the space needed to break ties between matchings by giving each edge an auxiliary weight. Storing one $\Theta(\log n)$-bit weight per edge of the complete graph takes $\Theta(n^2\log n)$ bits. Yet a matching uses at most one edge at each vertex. Can we use this fact to reduce the number of weights we need to store?

\subsection{Our Results}

We answer both questions with a single algorithm. For general graphs with polynomially bounded integer costs, $O(n\log n)$ catalytic bits suffice for minimum-cost perfect matching and minimum-cost maximum matching. Setting all costs to zero answers the question of Chakraborty, Datta and Shandilya. \Cref{tab:comparison} compares the bounds.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llll@{}}
\toprule
Problem & Graphs & Catalytic bits & Reference\\
\midrule
Min-cost maximum matching & Bipartite & $n^{O(1)}$ & \cite[Cor.~7.1]{AM}\\
Maximum matching & General & $n^{O(1)}$ & \cite[Thm.~4.3]{CDKMS}\\
Min-cost perfect matching & Planar & $O(n\log^2 n)$ & \cite[App.~C]{CDS}\\
\midrule
Min-cost maximum matching & General & $O(n\log n)$ & This work\\
Min-cost maximum matching & $O(n)$ edges & $O_h(n\log^{(h)} n)$ & This work\\
\bottomrule
\end{tabular}
\caption{All algorithms run in polynomial time with $O(\log n)$ bits of ordinary work space. The last two bounds also hold for minimum-cost perfect matching.}\label{tab:comparison}
\end{table}

On sparse graphs we can replace the logarithm by any fixed iterated logarithm. Already for $h=2$ we obtain $O(n\log\log n)$ catalytic bits. Let $\log^{(h)}$ denote $h$ iterations of $x\mapsto\max(1,\lceil\log_2 x\rceil)$. Counting parallel edges separately, put
\[
                 D(G)=\sum_{v\in V(G)}\log_2(\deg_G(v)+1).
\]
\begin{maintheorem}\label{thm:main}
Let $G$ be an explicitly given loopless undirected multigraph on $n$ vertices with $n^{O(1)}$ edges and integer costs of magnitude $n^{O(1)}$. For each fixed integer $h\ge1$, we can deterministically find a minimum-cost perfect matching or report infeasibility. We can also find a minimum-cost matching among those of maximum cardinality. Both algorithms return the size and cost along with the matching. They run in polynomial time using
\[
       O_h(\log n)\ \text{clean bits}
       \qquad\text{and}\qquad
       O_h\bigl(n\log^{(h)}n+D(G)\bigr)\ \text{catalytic bits}.
\]
They restore every initial tape exactly. The optimum values are independent of the tape. The choice among tied matchings may depend on it.
\end{maintheorem}

\Cref{sec:model} gives the precise conventions for space and for search.

\paragraph{When does a Pfaffian give the right cost?}
In the four-cycle example, the minimum-cost terms cancel. To detect such a cancellation we add a vertex $z$ and an expensive cycle through all vertices. We want the cost after deleting $z$, but we examine \emph{all} vertex deletions.

Let $H$ have an odd number of vertices and nonnegative integer costs. Label each edge $e$ by a field element $x_e$. In characteristic two the Pfaffian sums over perfect matchings of $H-v$,
\[
              F_v(t)=\sum_{M\in\mathcal M(H-v)}t^{c(M)}\prod_{e\in M}x_e .
\]
Fix the labels and suppose each $F_v$ is nonzero. Let $p_v$ be its least exponent with a nonzero coefficient and $d_v$ the minimum cost of a perfect matching of $H-v$. Give $e=ij$ length $a_e=c_e+p_i+p_j$. For any minimum spanning tree $T$,
\[
   \boxed{\quad p_v=d_v\ \text{for every }v
         \quad\Longleftrightarrow\quad a(T)=2\sum_v p_v .\quad}
\]
The tree length $a(T)$ uses only the observed orders $p_v$ and the input costs. In fact, $2\sum_v p_v-a(T)$ bounds every error $p_v-d_v$ from above (\cref{thm:gap}). Both results hold over any field.

\paragraph{Changing one edge label.}
If some $p_v$ is too large, changing one label $x_e$ can lower an order. How much can we lower a single order if we can choose the edge, the new label and the deletion? \Cref{thm:path} shows that \emph{every minimum spanning tree contains an edge attaining the largest possible decrease}. Even in a complete graph on $N$ vertices, it suffices to consider $N-1$ edges. The decrease may occur at a vertex other than $v$. To control all deletions at once, the algorithm changes several labels together and tracks the sum of the orders. It never needs to construct the tree.

\paragraph{A quantitative form of Geelen's theorem.}
Consider the Tutte matrix of an unweighted simple graph $G$ on $n$ vertices. Assign values from a field of at least $n$ elements to its variables. Record the rank $\rho$ and the set $X$ of vertices whose deletion preserves it. The rank should equal twice the maximum matching size, and $X$ should consist of the vertices that a maximum matching can leave unmatched. If either answer is wrong, changing one edge label can raise the rank or keep it fixed and strictly enlarge $X$. Geelen~\cite[Theorem~1.1]{Geelen} proved this for labels in $\{1,\ldots,n\}$ over the rationals.

Geelen observed that it suffices to test $O(n)$ edges~\cite[p.~63]{Geelen}. We ask how many must work. Let $q$ count the components of $G[X]$ and let $U$ be the set of neighbors of $X$ outside $X$. Choose a spanning tree in each component and one edge from each vertex of $U$ to $X$. For \emph{any} choice, at least
\[
                             n-\rho+|U|-q
\]
of the chosen edges admit an improvement, each by itself. The bound is tight and vanishes exactly when both answers are correct.

Why this expression? Add an isolated vertex if $n$ is even. Give the original edges cost zero and add cost-one edges with independent indeterminates as labels between all pairs. Then $p_v$ is half the nullity of the evaluated Tutte matrix after deleting $v$ and before adding the cost-one edges. The bound is exactly $2\sum_v p_v-a(T)$ (\cref{thm:geelen}).

\paragraph{Which edges can occur in an optimum?}
Return to $H$ and suppose all orders are correct. Our lengths now agree, up to sign, with those in the dual constructions of Gabow~\cite{Gabow} and Gabow and Sankowski~\cite[Section 5]{GS}. An edge occurs in a minimum-cost perfect matching of $H-v$ for some $v$ exactly when it belongs to some minimum spanning tree in these lengths.

Let $b_{ij}$ be the largest length on the path between $i$ and $j$ in $T$. By \cref{cor:insert}, the condition for edge $e=ij$ to occur in such a matching is $c_e+d_i+d_j=b_{ij}$. A tree edge satisfies this equality. For an edge outside $T$, equality means that we can exchange it for a longest edge on the path at no extra cost. A longer edge lies in no minimum spanning tree by the cycle property.

A set of new edges preserves the minimum costs for \emph{all} deletions if and only if each new $e=ij$ satisfies $c_e+d_i+d_j\ge b_{ij}$. Thus we can test the edges individually even when a matching can use several of them together.

\paragraph{Checking optimality in ordinary logspace.}
Within the bounds of \cref{thm:main}, the algorithm can output an $O(n\log n)$-bit certificate of optimality or infeasibility (\cref{cor:verify}).

The certificate lists one integer per vertex of the auxiliary graph. The verifier cannot assume these integers are Pfaffian orders. It checks the tree equality and one more condition. At every length threshold, each component formed by shorter edges must have odd size. Each component that avoids the deleted vertex must then have a matching edge leaving it. Counting these edges gives a lower bound on the cost without evaluating a Pfaffian.

\paragraph{Undirected distances with negative edges.}
A negative edge need not lie on a negative cycle, but replacing it by two opposite arcs would create one. We use the split graph of Gabow and Sankowski~\cite[Section 10]{GS} with a leaf added at the source. Deleting the leaf lets us test for a negative cycle anywhere in the graph. If there is none, deleting a copy of a target vertex instead gives its distance from the source after subtracting a fixed cost. One assignment of labels suffices for all targets, within the time and space bounds of \cref{thm:main} (\cref{cor:paths}).

\paragraph{Why the degree sequence matters.}
At a vertex $v$, a matching either uses one of $\deg_G(v)$ incident edges or leaves $v$ unmatched. The choices at all the vertices therefore take at most $D(G)+n$ bits to record, allowing for rounding. We group vertices according to how many bits their choices take. This lets us store the auxiliary weights and the information needed to restore the tape in $O(n+D(G))$ catalytic bits. If $G$ has $m$ edges, the average degree is $2m/n$, so concavity of the logarithm gives
\[
                   D(G)\le n\log_2(1+2m/n).
\]
Thus when $m=O(n)$, only the arithmetic requires more than linear catalytic space in our algorithm. The exponent in the running time may depend on $h$ and the fixed polynomial input bounds.

\newpage
\paragraph{Matrix products over binary extension fields.}
To compute the minimum cost, we need entries of matrix products over binary extension fields. A single vector of $n$ elements of $\F_{2^b}$ takes $nb$ bits. When $b=\Theta(\log n)$, even one vector exceeds our space bound on sparse graphs for $h>1$. We reduce the field degree before storing the vectors.
\begin{maintheorem}\label{thm:product}
Let $Q_1,\ldots,Q_k$ be $n$ by $n$ matrices over $\F_{2^b}$, given in a polynomial basis specified by a binary irreducible polynomial of degree $b$. Assume $k=n^{O(1)}$ and $b=O(\log n)$. For each fixed integer $h\ge1$, any entry of $Q_k\cdots Q_1$ can be computed in polynomial time with $O_h(\log n)$ clean bits and $O_h(n\log^{(h)}n)$ restored catalytic bits.
The same bound holds for a binary formula of depth $O(\log n)$ using matrix addition and ordered multiplication, provided gate types and leaf entries can be generated in logarithmic space from a root-to-gate path and the requested indices.
\end{maintheorem}

For example, the procedure that generates a matrix entry may read the edge labels, which the matching algorithm holds fixed throughout the call. The theorem also lets us compute any specified coefficient of a polynomial Pfaffian or determinant in characteristic two (\cref{cor:coeff}).

Catalytic evaluation of matrix formulas goes back to Buhrman et al.~\cite{BCKLS}. Cook and Pyne~\cite{CP} study how much memory reversible computations on successive layers require. Chakraborty, Datta and Shandilya~\cite[Theorem 3.4]{CDS} give a tradeoff for products over prime fields. When the number of factors and the field size are polynomial in $n$, fixing their tradeoff parameter to a constant gives $O(n\log^2 n)$ catalytic bits. Over a binary extension field of degree $b$, we reduce the computation of one binary coordinate to a matrix formula over an extension of degree $O(\log(b+2))$. The matrix dimension stays the same.

\paragraph{Lossy coding.}
Our approach also gives a parallel reduction to a total search problem. In \emph{lossy coding}~\cite{Korten,AM}, we are given a compressor $C$ from $s$ bits to $s-1$ bits and a decoder $D$ in the other direction. The task is to find a string $x$ for which $D(C(x))\ne x$. Two inputs must have the same compressed string, so the decoder must fail on at least one of them.

In the block version~\cite[Definition~8.1]{AD}, the compressor copies all but one word verbatim. It uses the remaining bits for the position of the omitted word and some advice for the decoder. In our reduction, the advice is the rank of the word in a short list.

Korten~\cite{Korten} related lossy coding to derandomization. Agarwala and Mertz~\cite[Section 1.3 and Theorem 6.3]{AM} reduced bipartite maximum matching to lossy coding and asked about general graphs. Agarwala and Dorfman~\cite[Section 8, before Corollary 8.8]{AD} observed that the algorithm of Chakraborty et al.\ for unweighted general matching gives a block lossy coding reduction with one word per edge. We obtain the following reduction for weighted matching.

\begin{maincorollary}\label{cor:lossy}
Either task of \cref{thm:main} reduces to one instance of block lossy coding on $O(n+D(G))$ input bits in words of $O(\log n)$ bits each. Given the graph, a logspace machine constructs polynomial-size threshold circuits of depth $O(\log n)$ for the compressor, the decoder and a map taking any decoding failure to a correct answer.
\end{maincorollary}

In particular, the three circuits are in $\cc{TC}^1$. On sparse graphs the input to the compressor has length $O(n)$. \Cref{sec:lossy} proves the corollary.

\section{Proof Overview}\label{sec:overview}

\paragraph{Isolation.}
A graph can have exponentially many perfect matchings. In their beautiful work on parallel matching, Mulmuley, Vazirani and Vazirani~\cite{MVV} showed how to \emph{isolate} one of them. Assign each edge an independent random integer weight from a sufficiently large polynomial range. If a perfect matching exists, then with high probability the minimum-weight perfect matching is unique.

Why does uniqueness help? Suppose we ask in parallel, for each edge, whether it belongs to some perfect matching. On a four-cycle the answer is yes for all four edges. Which two should we choose? If $M$ is the unique minimum-weight perfect matching, then
\[
       e\in M \quad\Longleftrightarrow\quad
       \text{deleting $e$ increases the minimum weight.}
\]
Here the minimum over an empty set is infinity. Thus we can recover all the edges of $M$ in parallel by computing minimum weights.

The proof of the Isolation Lemma~\cite[Lemma 1]{MVV} explains how to recover a weight when isolation fails. Choose the weights independently and uniformly from $\{1,\ldots,R\}$. Fix an edge $e=uv$ and all weights except $\omega_e$. Let $a$ be the minimum weight of a perfect matching of $G-e$ and $b$ the minimum weight of a perfect matching of $G-\{u,v\}$. A minimum-weight perfect matching avoiding $e$ has weight $a$. A minimum-weight perfect matching containing $e$ has weight $b+\omega_e$. Thus two minimum-weight perfect matchings can disagree on $e$ only if both minima are finite and
\[
                                 \omega_e=a-b .
\]
Neither $a$ nor $b$ depends on $\omega_e$, so the probability of a tie at $e$ is at most $1/R$. Any two distinct perfect matchings disagree on some edge. A union bound over the $m$ edges gives a probability of at least $1-m/R$ that the minimum is unique. Taking $R=mn^2$ gives probability at least $1-1/n^2$.

\paragraph{Isolation on a catalytic tape.}
We can use the bits on the catalytic tape as edge weights. But these bits are arbitrary. The weights could all be equal. Why should a lemma about random weights help?

The same equality that bounds the probability of a tie tells us how to compress the tape when isolation fails. If we can find an edge on which two minimum-weight perfect matchings disagree, we can erase its weight, use those bits for computation and later recover the weight by recomputing $a-b$ from the other weights.

Agarwala and Mertz~\cite{AM} implement this idea for bipartite matching. They consider matchings of increasing cardinality. At the first size $k+1$ at which isolation fails, the minimum-weight matching of size $k$ is still unique. Two shortest augmenting paths in the residual graph differ on an edge whose weight they can recover by computing distances~\cite[Lemmas 4.8 and 5.3--5.5]{AM}. Using the compression method of Cook, Li, Mertz and Pyne~\cite{CLMP}, they either obtain isolating weights or free enough space to run a polynomial-time matching algorithm.

When the input specifies integer costs $c_e$, we want to isolate one of the minimum-cost perfect matchings. As in the bipartite case~\cite[Corollary 7.1]{AM}, we give edge $e$ weight $Lc_e+\omega_e$, where $L$ exceeds the sum of the nonnegative auxiliary weights in any perfect matching. This preserves the order of distinct input costs and uses the auxiliary weights to break ties.

\paragraph{Computing the minimum cost before isolation.}
To recover the weight of $e$, we must first compute the minimum weights $a$ and $b$ in two smaller graphs. How can we compute those minima if we have yet to isolate a matching?

Arvind, Chakraborty and Datta~\cite[Theorem 3.3]{ACD} give a general reduction from weighted search to weighted decision in catalytic logspace. To apply their reduction, we need to compute the optimum value. For unweighted matching, Chakraborty et al.~\cite{CDKMS} use Geelen's algorithm~\cite{Geelen} to find the maximum cardinality. Any matching of that size suffices. Their search can therefore use a term that survives cancellation even if all terms of lower weight disappear. With prescribed costs, the first surviving term may already be too expensive.

\paragraph{Detecting cancellation.}
We first consider minimum-cost perfect matching with nonnegative integer costs. Let $\mathcal{M}(G)$ denote the set of perfect matchings of $G$. Over a field of characteristic two, the Pfaffian of the weighted Tutte matrix is the generating polynomial
\[
                  F_G(t)=\sum_{M\in\mathcal{M}(G)} t^{c(M)},
                  \qquad c(M)=\sum_{e\in M}c_e.
\]
The coefficient of $t^j$ is the parity of the number of perfect matchings of cost $j$. We write $\ord F_G$ for the least exponent of $t$ with nonzero coefficient, with $\ord 0=\infty$. A unique minimum-cost perfect matching contributes a coefficient of one, so $\ord F_G$ is its cost. As the four-cycle with diagonals shows, this equality can fail when there are several minimum-cost perfect matchings.

\paragraph{Conditioning on one edge.}
Suppose there are exactly two minimum-cost perfect matchings. Choose an edge $e$ on which they differ. In the sum over matchings containing $e$, exactly one of the two contributes to the coefficient at the minimum cost. Thus it suffices to try every edge and take the minimum order of these sums.

With four minimum-cost perfect matchings the same argument can fail. Consider \cref{fig:squares}. Each square has two perfect matchings of cost zero. A perfect matching using a joining edge must use both joining edges, and the remaining edges are then $34$ and $78$. Hence
\[
                         F_G(t)=2\cdot 2+t^2=t^2 .
\]
\begin{figure}[ht]
\centering
\begin{picture}(218,74)
\linethickness{0.8pt}
\put(19,12){\line(1,0){50}}\put(19,62){\line(1,0){50}}
\put(19,12){\line(0,1){50}}\put(69,12){\line(0,1){50}}
\put(149,12){\line(1,0){50}}\put(149,62){\line(1,0){50}}
\put(149,12){\line(0,1){50}}\put(199,12){\line(0,1){50}}
\put(69,12){\dashbox{4}(80,0){}}
\put(69,62){\dashbox{4}(80,0){}}
\put(19,12){\circle*{4}}\put(19,62){\circle*{4}}
\put(69,12){\circle*{4}}\put(69,62){\circle*{4}}
\put(149,12){\circle*{4}}\put(149,62){\circle*{4}}
\put(199,12){\circle*{4}}\put(199,62){\circle*{4}}
\put(10,12){\makebox(0,0){$3$}}\put(10,62){\makebox(0,0){$4$}}
\put(60,22){\makebox(0,0){$2$}}\put(60,52){\makebox(0,0){$1$}}
\put(158,22){\makebox(0,0){$6$}}\put(158,52){\makebox(0,0){$5$}}
\put(208,12){\makebox(0,0){$7$}}\put(208,62){\makebox(0,0){$8$}}
\put(109,23){\makebox(0,0){\small cost $1$}}
\put(109,51){\makebox(0,0){\small cost $1$}}
\end{picture}
\caption{Solid edges cost zero. Even after fixing one edge of a square, the two choices in the other square still cancel.}\label{fig:squares}
\end{figure}

Fix an edge in either square. The two choices in the other square still cancel, whether we require or forbid the fixed edge. All four minimum-cost perfect matchings avoid both joining edges. Thus for every edge, splitting the sum according to whether the matching uses that edge gives the polynomials $0$ and $t^2$, in some order. Their orders are $\infty$ and $2$. The minimum cost is zero.

\paragraph{Considering all vertex deletions.}
Add a vertex $z$ and a cycle of new edges of cost nine in the order
\[
                         z,5,1,2,3,4,6,7,8,z .
\]
Call the resulting graph $H$. In $H-z$, the perfect matchings of cost below nine are exactly the perfect matchings of $G$. They still give $t^2$ after cancellation.

Now delete $5$ instead of $z$. Every perfect matching of $H-5$ must use $z8$, the only edge left at $z$. That edge costs nine. To attain cost nine, we must match $7$ to $6$ along the original zero-cost edge. Only the first square remains, so exactly two matchings attain the minimum. Requiring edge $12$ leaves just one. An edge test that failed in $H-z$ now detects cancellation in $H-5$.

In general, if the original graph has $n$ vertices and edge costs at most $C_0$, give each new edge cost $nC_0+1$. This exceeds the cost of every original matching. Deleting any vertex leaves an even path of cycle edges. Its unique perfect matching uses only new edges. Every other perfect matching uses at least one cheaper original edge, so the term of highest degree cannot cancel. Thus every $F_{H-v}$ is nonzero, even if $G$ has no perfect matching.

\paragraph{The main lemma.}
Suppose $H$ is an odd graph in which every $F_{H-v}$ is nonzero. Let $p_v=\ord F_{H-v}$ and let $d_v$ be the minimum cost of a perfect matching in $H-v$. We always have $p_v\ge d_v$. Our main lemma shows how an edge test can detect a strict inequality.
\begin{quote}
If $p_v>d_v$ for some vertex $v$, then there are a vertex $u$ and an edge $e$ such that restricting the sum for $H-u$ to matchings containing $e$ gives a polynomial of order less than $p_u$.
\end{quote}
The vertex $u$ may differ from $v$. In particular, if none of these restrictions decreases the order, then \emph{all} the orders are correct. \Cref{thm:gap} proves a quantitative version over arbitrary fields using partial derivatives with respect to edge variables.

\paragraph{The spanning tree argument.}
Why should the minimum costs for different deletions be related? Set $P=\sum_v p_v$ and give each edge $e=ij$ length $c_e+p_i+p_j$. A perfect matching of $H-v$ covers every vertex except $v$ exactly once. Its minimum possible length is therefore
\[
                   d_v+\sum_{i\ne v}p_i=P-(p_v-d_v).
\]
Let $T$ be a minimum spanning tree in these lengths. We prove that its length is at most $2P-(p_v-d_v)$ for every $v$. If no restriction decreases the order, we also prove that its length is at least $2P$. Together these inequalities give $p_v=d_v$.

The upper bound compares two pairings. A perfect matching of $H-v$ pairs vertices. A term in a Pfaffian expansion pairs the edges of $T$. A subtree with $s$ vertices has $s-1$ edges and therefore contains at most
\[
       \left\lfloor s/2\right\rfloor+\left\lfloor(s-1)/2\right\rfloor=s-1
\]
pairs of the two kinds combined. \Cref{sec:tree} applies this count to the components obtained by deleting all tree edges above a given length. The algorithm never constructs the tree.

\paragraph{Why the lower bound involves derivatives.}
For each vertex $v$ and tree edge $e$, divide the sum for $H-v$ restricted to matchings using $e$ by the full sum for $H-v$. At unit labels this gives the matrix
\[
                    J_{ve}=\frac{\partial F_v/\partial x_e}{F_v},
                    \qquad v\in V(H),\quad e\in T .
\]
Here we differentiate the polynomial in the introduction before setting the labels to one. Each matching uses $e$ at most once, so differentiation selects precisely the terms we want. Adjoin a column of ones to make the matrix square. The key identity is
\[
             \ord\det[\,\one\mid J\,]=a(T)-2P .
\]
The order of a quotient is the order of its numerator minus that of its denominator. If no restriction lowers an order, every entry has nonnegative order. Products and sums preserve this property, so the determinant also has nonnegative order. This gives $a(T)\ge 2P$.

Why does a tree appear in this determinant? Changing the label on $ij$ changes just two entries of the Tutte matrix. After rescaling, the change contributes opposite terms at $i$ and $j$. Summing over one side of a tree cut cancels the two terms unless the cut separates the endpoints. For a tree edge only its own cut does so. This gives a diagonal matrix with one entry of order $a_e$ per tree edge. The matrix used to take these sums has determinant of order $2P$. We give the calculation in \cref{sec:lower}.

\paragraph{Changing one edge label.}
Give each edge $e$ a nonzero field element $x_e$ and replace $t^{c(M)}$ by $t^{c(M)}\prod_{e\in M}x_e$. With the other edge labels fixed, the polynomial for each deletion has the form
\[
                         A_v(t)+x_e B_v(t).
\]
Here $A_v$ sums over matchings avoiding $e$ and $B_v$ over matchings containing $e$, with the factor $x_e$ omitted. If $A_v$ and $B_v$ have the same finite order, at most one value of $x_e$ cancels their lowest-degree terms. If their orders differ, the order of the sum is the smaller of the two. Each deletion thus rules out at most one nonzero label. If the field has more than $|V(H)|$ nonzero elements, some choice of $x_e$ minimizes every order at once.

If $p_v>d_v$ for some $v$, the main lemma gives $u,e$ for which $\ord B_u<p_u$. The new label decreases $p_u$ without increasing any other order. Thus whenever some order is wrong, we can decrease $\sum_v p_v$.

For instance, start with all labels equal to one in \cref{fig:squares} and on the added cycle. Changing the label of edge $12$ to $x\notin\{0,1\}$ changes the coefficient of $t^9$ in $H-5$ from $1+1=0$ to $x+1\ne0$. In $H-z$ the two choices in the other square still cancel, so the order remains two. The sum of the orders records progress that we would miss by looking only at $H-z$. \Cref{ex:trace} shows what happens when we vary several edge labels together.

\paragraph{Reducing the number of variables.}
On a dense graph we cannot afford to store one field element per edge. Instead, number the edges incident to each vertex. We can record the choice at $v$ in $\lceil\log_2(\deg_H(v)+1)\rceil$ bits, with zero reserved for an unmatched or deleted vertex. Group consecutive vertices into blocks, ending a block once its total number of bits reaches $\lceil\log_2(|V(H)|+1)\rceil$. Each block uses $O(\log n)$ bits, even if some vertices have large degree.

For a block $B$, concatenate the choices of a matching $M$ into an integer $\sigma_B(M)$. Let $\sigma_B(e)$ be the code for the matching consisting of $e$ alone. At most one edge of $M$ contributes to the digit at any vertex, so adding the edge codes produces no carries. Hence
\[
                        \sigma_B(M)=\sum_{e\in M}\sigma_B(e).
\]
We can therefore multiply the term for $M$ by $X^{\sigma_B(M)}$ simply by multiplying the label of each edge $e$ by $X^{\sigma_B(e)}$. The coefficient of $X^j$ sums over matchings with the same choices in $B$. If $e$ has an endpoint $v$ in $B$, the digit at $v$ in code $j$ tells us whether all these matchings use $e$ or all avoid it.

The argument for one edge extends to a block. The coefficient of the lowest power of $t$ is now a nonzero polynomial in $X$. Its degree bounds the number of roots. We keep the degree polynomial in $n$ and take the field large enough to avoid the roots for all deletions at once. Thus if changing any one block variable cannot decrease $\sum_v p_v$, the main lemma still gives $p_v=d_v$ for every $v$.

\paragraph{Isolation and compression.}
Once we can compute minimum costs, we return to the Isolation Lemma. Give each block a secondary weight $\beta_B$. A matching with code $j$ at $B$ receives the additional weight $j\beta_B$. Fix the other weights. The minimum weight among matchings with code $j$ has the form $b_j+j\beta_B$. For two distinct codes these linear functions agree for at most one value of $\beta_B$. This generalizes the equality $\omega_e=a-b$ for a single edge.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Variable & Condition for compression & Bound on the number of values\\
\midrule
$X$ & A change decreases $\sum_v p_v$ & Sum of the polynomial degrees\\
$\beta_B$ & Two optimal matchings differ on $B$ & Number of pairs of codes\\
\bottomrule
\end{tabular}
\caption{With all other variables fixed, each condition holds for only a small set of values. We can store the index of a value in that set.}\label{tab:jobs}
\end{table}

For each block we can enumerate the values satisfying the condition in \cref{tab:jobs}. If the current value is on this list, we record the block and the rank of the value, then replace it with another word from the tape. Each replacement frees bits. We stop when all tests pass or we have enough free bits to store a fresh assignment for the value algorithm or a set of surviving vertices for the search algorithm. Undoing the replacements in reverse order restores the tape.

The same compression argument gives the reduction to lossy coding. Whenever a test fails, the compressor shortens the string by encoding one word by its rank. Any string that the decoder fails to recover must therefore pass all the tests. In \cref{sec:lossy} we show how to share a single set of field elements across all the minimum-cost queries, keeping the length of the string at $O(n+D(G))$.

\paragraph{The space for arithmetic.}
In characteristic two, the contributions from choosing two distinct edges at a vertex in opposite orders cancel. \Cref{sec:walk} uses this observation to compute the required Pfaffian coefficients by summing over weighted walks. This reduces the computation to matrix powering over a binary extension field.

A vector of $n$ elements of $\F_{2^b}$ occupies $nb$ bits. When $b=\Theta(\log n)$, even one vector would exceed our bound on sparse graphs for $h>1$. We first rewrite the matrix formula, reducing the extension degree from $b$ to $O(\log(b+2))$ while keeping the matrix dimension fixed. Interpolating once for several levels of the formula at a time keeps the depth logarithmic. After $h-1$ such reductions, we evaluate the formula using three vectors over the final field. This gives the $O_h(n\log^{(h)}n)$ bound of \cref{thm:product}.

\paragraph{Organization.}
Part~I assumes we can compute Pfaffian orders within the space bounds of \cref{lem:oracle} in \cref{sec:prelim}. \Cref{sec:tree} gives a test for cancellation, \cref{sec:value} computes the minimum cost and \cref{sec:search} finds a matching of that cost. Part~II implements the oracle. \Cref{sec:walk} reduces Pfaffian orders to matrix products, and \cref{sec:formula} proves the space bound for evaluating those products. \Cref{sec:main} combines the bounds to prove \cref{thm:main}. \Cref{sec:lossy} gives the reduction to block lossy coding. The applications in \cref{sec:applications} can be read independently of each other. We conclude with open problems in \cref{sec:open}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation}

All logarithms are binary. As in \cref{thm:main}, $\log^{(h)}$ denotes $h$ iterations of $x\mapsto\max(1,\lceil\log_2 x\rceil)$.

Graphs are loopless undirected multigraphs. The input lists the vertices, including isolated ones, and the edges. Parallel edges count separately in degrees. Write $\mathcal M(G)$ for the set of perfect matchings of $G$ and $c(M)=\sum_{e\in M}c_e$ for the cost of a matching. Recording at each vertex which incident edge is used, or that it is unmatched, takes at most $D(G)+n$ bits, where $D(G)=\sum_v\log_2(\deg_G(v)+1)$.

For a polynomial $F$ in $t$, write $[t^u]F$ for the coefficient of $t^u$ and $\ord F$ for the least exponent with a nonzero coefficient. Set $\ord 0=\infty$. Orders add under multiplication, so for rational functions we put $\ord(F/G)=\ord F-\ord G$ when $G\ne0$.

\subsection{Catalytic computation}\label{sec:model}

A \emph{catalytic logspace machine}~\cite{BCKLS} has a read-only input tape, a write-only output tape, a work tape of $O(\log n)$ bits that starts blank, and a catalytic tape of polynomial length. For every input and every initial string on the catalytic tape, the machine must halt with a correct answer and restore that string exactly. We call the ordinary work bits \emph{clean} and measure the number of \emph{catalytic} bits separately.

The class $\cc{CL}$ consists of decision problems solvable by such machines. In $\cc{CLP}$ the machine must also run in polynomial time for every input and every initial string. In particular, \cref{thm:main} puts feasibility and comparison of the optimum with a given threshold in $\cc{CLP}$.

\paragraph{Search problems.}
We follow the relational convention of Agarwala and Dorfman~\cite[Definitions 2.9 and 6.2]{AD}. For every initial string on the catalytic tape, the machine must output a valid answer. The optimum value is independent of the string, but the choice among tied matchings may depend on it, as in \cref{ex:unstable}. \emph{Stable} search would require the same witness for every initial string.

\paragraph{Subroutines.}
A subroutine may read parameters that the caller holds fixed during the call. It uses a disjoint region of the catalytic tape and restores it before returning. Successive calls can reuse that region. When the algorithm deletes vertices, we still measure space in terms of the number of vertices before the deletions.

\subsection{Pfaffians in characteristic two}\label{sec:pfaffian}

A matrix $A$ is alternating if $A\tr=-A$ and its diagonal is zero. Write $A_{\widehat v}$ for the matrix with row and column $v$ deleted. For $A$ of order $2r$, its Pfaffian is the signed sum over pairings of the indices. A pairing $\{i_1j_1,\ldots,i_rj_r\}$ with $i_k<j_k$ contributes $\prod_k A_{i_kj_k}$ times the sign of the permutation $(i_1,j_1,\ldots,i_r,j_r)$. The empty Pfaffian is one. We use the classical identity~\cite{Rote}
\[
                           \det A=(\pf A)^2 .
\]
In characteristic two there is a short proof. If a permutation in the determinant expansion has cycles of length at least three, reverse the first such cycle in order of least element. The two permutations give equal terms, which cancel. Fixed points contribute zero diagonal entries. The remaining permutations are products of disjoint transpositions covering all the indices. Each pairing thus contributes its square, and the sum of the squares is the square of the sum.

\paragraph{Graph matrices.}
For an ordered graph $G$ with nonnegative integer costs $c_e$ and labels $x_e$ in a field $K$, its weighted Tutte matrix~\cite{Tutte,Lovasz} has entries
\[
  A_{ij}=\sum_{e=ij}x_et^{c_e},\quad A_{ji}=-A_{ij}\quad(i<j),\qquad A_{ii}=0 .
\]
The sum includes all parallel edges between $i$ and $j$. For $G$ of even order in characteristic two, the signs disappear and
\[
                  \pf A(t)=\sum_{M\in\mathcal M(G)} t^{c(M)}\prod_{e\in M}x_e .
\]
With every label equal to one, $[t^j]\pf A(t)$ is the parity of the number of perfect matchings of cost $j$. In general
\[
                    \ord\pf A(t)\ \ge\ \min_{M\in\mathcal M(G)} c(M),
\]
where the minimum of the empty set is infinity. A unique minimum-cost perfect matching with nonzero edge labels gives equality. When several matchings attain the minimum, their terms may cancel.

\clearpage
\subsection{The Pfaffian-order oracle}

In Part~I the matching algorithm supplies a procedure that evaluates individual entries of a polynomial matrix. The oracle returns the least exponent with a nonzero coefficient in its Pfaffian, or $\infty$ if the Pfaffian vanishes.

\begin{lemma}[Pfaffian-order oracle]\label{lem:oracle}
Let $A(t)$ be an alternating matrix of order $m=2r=O(n)$ over $K[t]$, with entries of degree at most $C=n^{O(1)}$. Let $K=\F_q$ be given in a polynomial basis, where $q=2^b$, $b=O(\log n)$ and
\[
                         q-1>mr(rC+1+C).
\]
Suppose that, given $i,j$ and $\alpha\in K$, we can compute $A_{ij}(\alpha)$ in polynomial time and logarithmic space from the input and fixed parameters. For every fixed $h\ge1$ we can deterministically compute $\ord\pf A(t)$ in polynomial time using $O_h(\log n)$ clean bits and $O_h(n\log^{(h)}n)$ catalytic bits. The algorithm restores its entire catalytic tape.
\end{lemma}

We prove \cref{lem:oracle} in \cref{sec:walk} using \cref{thm:product}, which we prove independently in \cref{sec:formula}. The field size permits interpolation of the full product of walk polynomials in \cref{sec:walk}. For the matching algorithm, one can now go directly to the compression lemma in \cref{sec:exchange}.

\subsection{Binary fields and coefficient extraction}\label{sec:interp}

We represent $\F_{2^b}$ as $\F_2[X]/(f)$ for a binary irreducible polynomial $f$ of degree $b$. We store an element by its $b$ coefficients in the basis $1,X,\ldots,X^{b-1}$. Every string of $b$ bits is a field element. This lets us use arbitrary contents of the catalytic tape as vectors over the field.

For $b=O(\log n)$ we can find $f$ by enumerating monic binary polynomials of degree $b$ and trial-dividing by all monic polynomials of degrees $1$ through $\lfloor b/2\rfloor$. Irreducibles exist in every positive degree. This construction and field arithmetic take polynomial time and logarithmic space.

\begin{lemma}[Coefficient extraction]\label{lem:extract}
Let $q$ be a power of two. For a polynomial $F$ over $\F_q$ of degree less than $q-1$,
\begin{equation}\label{eq:interp}
            [t^u]F=\sum_{\alpha\in\F_q^\times}\alpha^{-u} F(\alpha)
            \qquad(0\le u<q-1).
\end{equation}
\end{lemma}
\begin{proof}
By linearity we need only check which monomials survive the sum. Take $F=t^j$ with $0\le j<q-1$. If $j=u$, the sum on the right is $q-1=1$ in characteristic two. Otherwise let $\gamma$ generate the cyclic group $\F_q^\times$. Summing over the powers of $\gamma$ gives a geometric sum of $q-1$ terms with ratio $\gamma^{j-u}\ne1$, so the sum is zero.
\end{proof}

The degree bound must hold for the whole polynomial. For example, $1$ and $t^{q-1}$ agree at every nonzero field element but have different constant coefficients. We also use \eqref{eq:interp} entry by entry for polynomial matrices.

\clearpage
\subsection{Compression by reversible replacement}\label{sec:exchange}

If only a few values of a word fail a test once the other words are fixed, we can describe a failing value by its rank among them. We use the compression method of Cook, Li, Mertz and Pyne~\cite{CLMP} in the form used by Agarwala and Mertz~\cite[Section 5]{AM}.

\begin{lemma}[Reversible replacement]\label{lem:exchange}
Let $g,\mu,\kappa$ be positive integers with $g=n^{O(1)}$, $\kappa=O(\log n)$ and $2^\kappa>g\mu$. Suppose we have $g$ active words of $2\kappa$ bits each and a test for each position $i$. Once the other words are fixed, at most $\mu$ values of word $i$ fail test $i$. Each test depends only on the active words and fixed input parameters. It runs in polynomial time with logarithmic clean space and a separate catalytic tape that it restores.

Give the machine $2g$ additional reserve words of $2\kappa$ bits each. It can run one of the following procedures and afterwards restore all $3g$ words.
\begin{enumerate}
\item Run a procedure that reads an assignment passing all $g$ tests.
\item Run a procedure with $2\kappa g$ initialized bits, leaving the active words alone.
\end{enumerate}
The outcomes of the tests determine which procedure the machine runs. Both procedures may use the separate catalytic tape and must restore it. Apart from the procedures and tests, the machine uses $O(\log n)$ clean bits and polynomial time.
\end{lemma}
\begin{proof}
We will save $\kappa$ bits at each failure by recording just the position and rank of the failing word, then reconstruct the words in reverse order.

Test all active words. If they all pass, run the first procedure. Otherwise let $i$ be the first position that fails. Enumerate all $2^{2\kappa}$ possible values at position $i$ in increasing order, keeping the other words fixed. Find the zero-based rank of the current value among those that fail. The pair consisting of $i$ and this rank has at most $g\mu<2^\kappa$ possibilities, so it fits in $\kappa$ bits.

Move the next unused reserve word into position $i$. In the vacated slot write the pair followed by $\kappa$ zeros. After each replacement, check how many reserve words we have used.
\begin{itemize}
\item If we have used all $2g$ reserve words, run the second procedure. The last $\kappa$ bits of each slot give $2\kappa g$ initialized bits.
\item Otherwise, retest the active words. If all tests pass, run the first procedure. If a test fails, replace the word at the first failing position.
\end{itemize}

Undo the replacements in reverse order. At each step, every other active word is exactly as it was when the record was written, since we have undone all later replacements. Recompute the list of failing values at position $i$ and recover the displaced word by its rank. Copy the current word at $i$ back into its entire reserve slot and restore the displaced word at $i$. We read only the first half of each reserve slot to recover the displaced word. The second procedure can therefore overwrite every bit in the second halves. Repeated replacements at the same position cause no difficulty because we undo the last one first.

An index, a rank, the current and trial words, and the record count take logarithmic clean space. Every scan has polynomial length since $\kappa=O(\log n)$. The $3g$ words use $6\kappa g$ catalytic bits.
\end{proof}

\clearpage
\subsection{Evaluating matrix formulas with three registers}\label{sec:bc}

A \emph{matrix formula} is a binary tree whose leaves are $n$ by $n$ matrices and whose internal gates compute sums or ordered products of their children. Given a path of left and right choices from the root, we require that the gate type or any requested entry of a leaf can be computed in polynomial time and logarithmic space.

We use the three-register construction of Ben-Or and Cleve~\cite{BC}. Let $v_1,v_2,v_3$ be vectors in $\F_{2^b}^n$. For distinct $i,j$ let $S_{ij}(A)$ replace $v_i$ by $v_i+Av_j$ and leave the other vectors alone. In characteristic two each operation undoes itself. With $k$ the third register, direct calculation gives
\begin{align*}
  S_{ij}(A+B)&=S_{ij}(A)S_{ij}(B),\\
  S_{ij}(AB)&=S_{ik}(A)S_{kj}(B)S_{ik}(A)S_{kj}(B).
\end{align*}
Read the second line from right to left. The two additions to $v_i$ use values of $v_k$ that differ by $Bv_j$. The original contents of $v_k$ cancel, and $v_k$ itself is restored.

\begin{lemma}[Three-register evaluation]\label{lem:registers}
Let $Q$ be the value of a matrix formula of depth $\delta=O(\log n)$ over $\F_{2^b}$ with $b=O(\log n)$, given as above. Any entry $Q_{ij}$ can be computed in polynomial time with $O(\log n)$ clean bits and three registers of $nb$ catalytic bits each, which are restored.
\end{lemma}
\begin{proof}
We implement $S_{12}(Q)$ on arbitrary vectors and run it twice with a known difference between the two inputs. Subtracting the results will remove the dependence on the initial vectors.

Expand the two identities recursively to implement $S_{12}(Q)$ with at most $4^\delta$ leaf operations. Index positions by strings of $\delta$ base-four digits, using any known logarithmic upper bound for $\delta$. At a product gate the digit selects one of the four factors and determines the new register pair. At a sum gate digits $0,1$ select the two children and digits $2,3$ give identities. A leaf reached early acts only when the remaining digits are all zero. Thus the path and register pair suffice to generate each operation. Apply the factors from right to left. Each leaf updates one target entry at a time from a fixed source vector.

To read $Q_{ij}$, run the sequence on the three arbitrary vectors, observe coordinate $i$ of $v_1$ and undo the sequence in reverse order. Add $\ee_j$ to $v_2$, run the sequence again, take the second reading, undo the sequence and finally undo the addition. The difference of the two readings is
\[
                 \bigl(Q(v_2+\ee_j)\bigr)_i-(Qv_2)_i=Q_{ij}.
\]
Every bit has now been restored. The sequence has polynomial length, and its index, a path and a constant number of scalar registers fit in logarithmic clean space.
\end{proof}

\clearpage
\part{The matching algorithm}

We use \cref{lem:oracle} as a black box. If an oracle call needs $S(n)$ catalytic bits, we will need only $O(n+D(G))$ additional catalytic bits to compute the optimum and recover a matching. We first explain how the orders returned by the oracle can certify the minimum cost even when several matchings attain it.

\section{Cancellation in vertex-deleted Pfaffians}\label{sec:tree}

The order of a single Pfaffian can overestimate the minimum cost. In \cref{fig:squares}, even restricting the sum to matchings that contain a specified edge fails to reveal the minimum, whichever edge we choose. Now consider an odd graph for which every vertex-deleted Pfaffian is nonzero. We prove that if one order exceeds the minimum cost, changing a single edge label can lower an order. The order that drops may belong to a different deletion.

The proof compares two bounds on the length of the same minimum spanning tree. For the upper bound we count pairs below each length threshold. For the lower bound we take the determinant of a matrix of derivatives. Both arguments use the same tree cuts and work over any field. We keep the signs in the polynomial identities. Multiplying an entire polynomial by $-1$ leaves its order unchanged.

\subsection{Setup and statement}

Let $H$ have ordered vertex set $\{1,\ldots,N\}$, where $N=2r+1\ge3$. Give each edge $e$ a nonnegative integer cost $c_e$ and a label $x_e$ in a field $K$. Let $A$ be the weighted Tutte matrix of $H$ as in \cref{sec:pfaffian}. For each vertex $v$ define
\[
 f_v=(-1)^{v+1}\pf(A_{\widehat v}),\qquad
 p_v=\ord f_v,\qquad d_v=\min_{M\in\mathcal M(H-v)}c(M).
\]
Every term of $f_v$ comes from a perfect matching of $H-v$ and has degree at least $d_v$. Thus $p_v\ge d_v$, and $p_v-d_v$ measures the error in reading the minimum cost from the Pfaffian.

Assume throughout that every $p_v$ is finite. This forces $H$ to be connected. Since $N$ is odd, some component $O$ has odd order. If a vertex $v$ lay outside $O$, then $O$ would still be an odd component of $H-v$. There could be no perfect matching of $H-v$, contradicting $f_v\ne0$.

\paragraph{Changing one label.}
A matching uses an edge at most once. Thus $f_v$ has degree at most one in each label. Differentiate with respect to $x_e$ before assigning the labels their field values, and write
\[
       g_{ve}=\frac{\partial f_v}{\partial x_e},
       \qquad f_v(x_e+\lambda)=f_v(x_e)+\lambda g_{ve}
       \quad(\lambda\in K),
\]
with the other labels fixed. The sum for $g_{ve}$ keeps just the matchings that use $e$ and omits the factor $x_e$. This description works even if $x_e=0$. If $v$ is an endpoint of $e$, then $g_{ve}=0$. In all cases
\begin{equation}\label{eq:derivmin}
                           \ord g_{ve}\ge d_v ,
\end{equation}
since omitting the label leaves the power of $t$ unchanged.

\newpage
\begin{lemma}[Local test]\label{lem:local}
If $\ord g_{ve}\ge p_v$ for every $v,e$, then $p_v=d_v$ for every $v$.
\end{lemma}

If $\ord g_{ve}<p_v$, increasing $x_e$ by one lowers the order to $\ord g_{ve}$. Otherwise no change of this label can lower $p_v$. Thus \cref{lem:local} says that if no single label change improves any of the orders, they are all correct. This test concerns one order at a time. A change can raise another order or even make a Pfaffian vanish. In \cref{lem:roots} we choose a value that works for all deletions at once. The quantitative bound below also gives a rate of convergence in \cref{rem:rate}.

\paragraph{Measuring the error by tree length.}
Put $P=\sum_v p_v$ and give each edge $e=ij$ the length
\[
                             a_e=c_e+p_i+p_j .
\]
To compare this with the dual construction of Gabow~\cite{Gabow}, call a graph \emph{factor-critical} if deleting any vertex leaves a perfect matching. Our graph is factor-critical since all $f_v$ are nonzero. Give each edge weight $-c_e$ and maximize weight. The optimum after deleting $v$ is $-d_v$. For unit vertex demands, Gabow and Sankowski~\cite[Section 5.1, before Lemma 21]{GS} add the two endpoint optima to the weight of $e=ij$, obtaining
\[
               \zeta(e)=(-d_i)+(-d_j)+(-c_e).
\]
They use the optimal values to construct a tree of nested blossoms by contraction~\cite[Sections 5.2--5.3]{GS}. We take a spanning tree on the original vertices. Its edge lengths satisfy $a_e=-\zeta(e)$ when the orders are exact. Cancelled terms can make $a_e$ larger.

A perfect matching of $H-v$ covers each vertex other than $v$ exactly once. Its length is therefore its cost plus $\sum_{i\ne v}p_i$. In particular,
\begin{equation}\label{eq:matchlength}
     \min_{M\in\mathcal M(H-v)}\sum_{e\in M}a_e
        =d_v+P-p_v=P-(p_v-d_v).
\end{equation}
If all orders are correct, the minimum length is $P$ for every deletion. An error of size $s$ at $v$ makes this minimum shorter by exactly $s$.

Fix a minimum spanning tree $T$ in the lengths $a$, allowing edges with zero labels. Let
\[
   \Delta_v=\max\bigl(\{0\}\cup\{p_v-\ord g_{ve}:e\in T\}\bigr).
\]
This is the largest decrease in $p_v$ obtainable by changing one tree-edge label. The next theorem relates these decreases to the error through a single quantity, the difference between $2P$ and the length of $T$.

\begin{theorem}[Quantitative cancellation bound]\label{thm:gap}
\[
 \max_v(p_v-d_v)
 \ \le\ 2P-\sum_{e\in T}a_e
 \ \le\ \sum_v\Delta_v-\min_v\Delta_v
 \ \le\ \sum_v(p_v-d_v).
\]
\end{theorem}

In particular, writing $a(T)=\sum_{e\in T}a_e$, we have
\begin{equation}\label{eq:criterion}
      a(T)=2P \quad\Longleftrightarrow\quad p_v=d_v\quad\text{for every }v .
\end{equation}
If $a(T)=2P$, the first inequality forces every error to vanish. Conversely, zero errors force $2P-a(T)=0$ by the two outer bounds.

We prove the first inequality in \cref{sec:upper} and the second in \cref{sec:lower}, then combine them with \eqref{eq:derivmin}. First we deduce the local test.

\begin{proof}[Proof of \cref{lem:local}]
Apply \cref{thm:gap} with every $\Delta_v=0$, as guaranteed by the hypothesis. Then
\[
        0\le\max_v(p_v-d_v)\le 2P-\sum_{e\in T}a_e\le0 .
\]
Since every $p_v-d_v$ is nonnegative, each one is zero.
\end{proof}

\begin{example}[Tightness]\label{ex:triangle}
On a triangle, join vertices $1$ and $2$ by three parallel edges. Two have cost zero and labels $1,-1$, and the third has cost $s>0$ and label $1$. Each other side has one edge of cost zero and label $1$. Then
\[
      f_1=A_{23}=1,\qquad f_2=-A_{13}=-1,\qquad
      f_3=A_{12}=1-1+t^s=t^s .
\]
Thus $p=(0,0,s)$, $d=(0,0,0)$ and $P=s$. The two cancelling edges have length zero and every other edge has length $s$. A minimum spanning tree uses one cancelling edge $e$ and has length $s$. Since $g_{3e}=1$, we have $\Delta_3=s$ and $\Delta_1=\Delta_2=0$. All four quantities in \cref{thm:gap} equal $s$.
\end{example}

\subsection{The cut matrix}\label{sec:cut}

We want to pair the $2r$ edges of $T$ using a Pfaffian of order $P$. We first rescale $A$ so that deleting any one vertex gives a Pfaffian of this order. We then use the cuts of the tree to index the new matrix by its edges.

\begin{claim}\label{cl:kernel}
The column vector $f=(f_v)_v$ satisfies $Af=0$.
\end{claim}
\begin{proof}
For each $i$ we construct a matrix with two equal rows whose Pfaffian is $(Af)_i$. Insert a new first index $0$ in $A$, copying row and column $i$ to this index. The resulting alternating matrix $A'$ has determinant zero, so $(\pf A')^2=0$ and $\pf A'=0$.

In the expansion along index $0$, pairing $0$ with $j$ moves $j$ from position $j+1$ to position $2$. This takes $j-1$ transpositions, giving the sign $(-1)^{j-1}=(-1)^{j+1}$. The remaining matrix is $A_{\widehat j}$ in its original order. Hence
\[
   0=\pf A'
    =\sum_{j=1}^N(-1)^{j+1} A'_{0j}\pf(A_{\widehat j})
    =\sum_{j=1}^N A_{ij} f_j=(Af)_i .
\]
This identity holds for every assignment of the labels, even if some $f_v$ vanishes.
\end{proof}

In characteristic two there is a direct combinatorial explanation. The sum $\sum_j A_{ij} f_j$ runs over pairs consisting of an edge $ij$ and a perfect matching $M$ of $H - j$. The matching $M$ pairs $i$ with some vertex $k \ne j$. Replacing $ik$ by $ij$ in $M$ gives a perfect matching of $H - k$, and the pair $(ik, M - ik + ij)$ has the same product. This pairing is an involution without fixed points, so the terms cancel.

\paragraph{Rescaling by the Pfaffians.}
Let $D=\diag(f_v)$ and $M=DAD$. For $i<j$, the contribution of $e=ij$ to $M_{ij}$ is $x_e t^{c_e}f_i f_j$. This contribution has order $c_e+p_i+p_j=a_e$ if $x_e\ne0$ and infinity otherwise. Also, $D\one=f$, so by \cref{cl:kernel} and alternation,
\begin{equation}\label{eq:zero-sums}
                  M\one=DAf=0,\qquad \one\tr M=0 .
\end{equation}
For every $z$, each pairing in $\pf(M_{\widehat z})$ uses each index other than $z$ once. Pulling out the corresponding factors gives
\begin{equation}\label{eq:scaledpf}
 \pf(M_{\widehat z})
   =\pf(D_{\widehat z}A_{\widehat z}D_{\widehat z})
   =\Bigl(\prod_{v\ne z} f_v\Bigr)\pf(A_{\widehat z})
   =(-1)^{z+1}\prod_v f_v .
\end{equation}

\paragraph{From vertices to cuts.}
Root $T$ at $z$. Removing a tree edge $e$ splits $T$ into two subtrees. Let $S_e$ be the indicator row of the subtree away from $z$. Call the endpoint of $e$ in that subtree the child and the other endpoint the parent. Index the tree edges by their children in the original vertex order, omitting $z$. Stack the rows $S_e$ in that order to obtain a $2r$ by $N$ matrix $S$, and put
\[
                              C=SMS\tr .
\]
Thus $C$ is alternating, with a row and a column for each tree edge.

\begin{claim}\label{cl:cut}
We have $\pf C=(-1)^{z+1}\prod_v f_v$. In particular,
\begin{equation}\label{eq:pfC}
                     \ord\pf C=P,\qquad \ord\det C=2P .
\end{equation}
\end{claim}
\begin{proof}
We show that passing to cuts is a change of coordinates of determinant one after deleting $z$. Each row of $S$ indicates a subtree that excludes $z$. Thus column $z$ of $S$ is zero. Deleting this column gives a square matrix $S'$ with
\[
                  C=S'M_{\widehat z}(S')\tr .
\]
Simultaneously permute the rows and columns of $S'$ so that parents precede children. The row for each child has a one on the diagonal. Its other ones are at descendants, all of whom come later. Thus the reordered matrix is unit upper triangular. The two permutations have the same sign, so $\det S'=1$ in the original order as well.

For an even alternating matrix $X$ and a square matrix $R$ of the same size, $\pf(RXR\tr)=\det(R)\pf X$. Each pairing uses every index once, so the left side is multilinear in the rows of $R$. It vanishes when two rows agree, since then $\det(RXR\tr)=0$. Expanding this alternating multilinear function in the unit rows gives the determinant of $R$ times its value at the identity. Applying the formula and \eqref{eq:scaledpf} gives
\[
             \pf C=\det(S')\pf(M_{\widehat z})=(-1)^{z+1}\prod_v f_v .
\]
Taking orders and using $\det C=(\pf C)^2$ proves \eqref{eq:pfC}.
\end{proof}

\subsection{The upper bound}\label{sec:upper}

For each $v$ we will show that the length of $T$ is at most the combined length of two pairings. A perfect matching of $H-v$ pairs $2r$ vertices. A term in $\pf C$ pairs the $2r$ tree edges. We compare the resulting $2r$ lengths with the $2r$ edge lengths of $T$.

\paragraph{Choosing the pairing of tree edges.}
By \eqref{eq:pfC}, $[t^P]\pf C\ne0$. At least one pairing $\pi$ contributes a nonzero coefficient at that degree, so its product of entries has order at most $P$. Give a pair $\{e,e'\}$ length $\ell(e,e')=\ord C_{ee'}$. Orders add under multiplication, so
\begin{equation}\label{eq:pairing}
             \sum_{\{e,e'\}\in\pi}\ell(e,e')\le P .
\end{equation}
In particular, each length in this pairing is finite.

\paragraph{Components below a threshold.}
Fix a positive integer $k$. Let $H_{<k}$ consist of all vertices of $H$ and all edges of length less than $k$. Let $T_{<k}$ be the forest obtained by imposing the same threshold on $T$.

\begin{claim}\label{cl:components}
The graphs $H_{<k}$ and $T_{<k}$ have the same connected components. Each component $U$ induces a subtree of $T$ whose edges all have length less than $k$.
\end{claim}
\begin{proof}
Use the cycle property of a minimum spanning tree. For each edge of $H_{<k}$, the path in $T$ between its endpoints uses only edges of length less than $k$. Otherwise adding this edge and removing a path edge of length at least $k$ gives a shorter spanning tree. Thus any two vertices connected in $H_{<k}$ are connected in $T_{<k}$, and the reverse follows by inclusion.

The vertices of $U$ are therefore connected by edges of $T_{<k}$. An additional tree edge within $U$ would form a cycle with the path already joining its endpoints. Hence these are all the edges of $T$ within $U$.
\end{proof}

\begin{claim}\label{cl:localize}
If $\ell(e,e')<k$, there is one component of $H_{<k}$ containing both endpoints of $e$ and both endpoints of $e'$.
\end{claim}
\begin{proof}
We keep just the terms of degree less than $k$ in $M$ and examine the contribution from each component. Call the resulting matrix $M^{<k}$. An edge of length at least $k$ contributes nothing to it, by the rescaling in \cref{sec:cut}. Thus $M^{<k}$ is block diagonal by components of $H_{<k}$. Every row sum and column sum vanishes coefficient by coefficient by \eqref{eq:zero-sums}, so the same is true within each block $M^{<k}_U$.

The entries of $S$ are constants. Writing $S_e|_U$ for the restriction of row $S_e$ to $U$, we get
\[
 C_{ee'}\equiv S_e M^{<k} S_{e'}\tr
     =\sum_U (S_e|_U)\,M^{<k}_U\,(S_{e'}|_U)\tr
     \pmod{t^k}.
\]
If $S_e|_U$ is constant, it is zero or the all-ones row. In either case the summand vanishes, using the zero column sums in the second case. A constant $S_{e'}|_U$ likewise gives zero by the row sums.

Now suppose at least one endpoint of $e$ lies outside $U$. The subtree on $U$ from \cref{cl:components} does not use $e$, so it remains connected when we remove $e$ from $T$. All its vertices lie on the same side of the cut. Thus $S_e|_U$ is constant. The same argument applies to $e'$. If $\ell(e,e')<k$, the displayed sum is nonzero modulo $t^k$, so at least one component must contain both edges.
\end{proof}

\paragraph{Comparing the lengths.}
To compare the total lengths, we count how many entries in each list fall below each threshold.

\begin{claim}\label{cl:lists}
Let $x,y$ be equally long lists of nonnegative integers. Suppose that for every positive integer $k$, at most as many entries of $x$ as of $y$ are less than $k$. Then $\sum_i x_i\ge\sum_i y_i$.
\end{claim}
\begin{proof}
Compare the lists position by position after sorting each in increasing order. Write $x_{(i)}$ and $y_{(i)}$ for the entries in position $i$. If $x_{(i)}<y_{(i)}$, take $k=y_{(i)}>0$. At least $i$ entries of $x$ are less than $k$, while at most $i-1$ entries of $y$ are. This contradicts the hypothesis. Thus $x_{(i)}\ge y_{(i)}$ for every $i$, and summing proves the claim.
\end{proof}

\pagebreak[3]
\begin{claim}[Upper bound on the tree length]\label{cl:upper}
For each vertex $v$, $\sum_{e\in T}a_e\le 2P-(p_v-d_v)$.
\end{claim}
\begin{proof}
We count the short pairs of both kinds within each component and apply \cref{cl:lists}. Fix $v$ and choose a minimum-length perfect matching $M_v$ of $H-v$. Form a list $x$ from the $r$ lengths of pairs in $\pi$ and the $r$ edge lengths of $M_v$. Let $y$ list the $2r$ edge lengths of $T$.

Fix $k$ and consider a component $U$ of $H_{<k}$ with $s$ vertices. By \cref{cl:components} it contains exactly $s-1$ tree edges of length less than $k$. Every pair in $\pi$ of length less than $k$ uses two such edges in one component by \cref{cl:localize}. Since the pairs are disjoint, $U$ accounts for at most $\lfloor(s-1)/2\rfloor$ of them. Each edge of $M_v$ of length less than $k$ also lies within one component. At most $\lfloor s/2\rfloor$ such edges fit in $U$, since their endpoints are disjoint. Together the two counts are at most
\[
               \left\lfloor\frac{s-1}{2}\right\rfloor
                  +\left\lfloor\frac{s}{2}\right\rfloor=s-1 .
\]
Summing over components, at most as many entries of $x$ as of $y$ are less than $k$. By \cref{cl:lists}, \eqref{eq:pairing} and \eqref{eq:matchlength},
\[
 \sum_{e\in T}a_e=\sum_i y_i\le\sum_i x_i
   =\sum_{\{e,e'\}\in\pi}\ell(e,e')+\sum_{e\in M_v}a_e
   \le P+\bigl(P-(p_v-d_v)\bigr).
 \qedhere
\]
\end{proof}

\subsection{The lower bound}\label{sec:lower}

For each tree edge $e$, we want to measure how much the orders can drop when we change its label. Divide the change in $f_v$ by $f_v$ itself. This gives the $N$ by $(N-1)$ matrix $J$ over $K(t)$ with entries
\begin{equation}\label{eq:ratio}
            J_{ve}=\frac{g_{ve}}{f_v},
            \qquad \ord J_{ve}=\ord g_{ve}-p_v\ge-\Delta_v .
\end{equation}
If changing $x_e$ lowers $p_v$ by $s>0$, then $J_{ve}$ has order $-s$. We will relate these orders to the length of $T$ by computing the determinant of $R=[\,\one\mid J\,]$.

\paragraph{Changing one label.}
The following identity holds for any edge $e$, whether or not it belongs to $T$. For an edge outside $T$ define $J_{\cdot e}$ by the same ratio.

\begin{claim}\label{cl:change}
For $e=ij$ with $i<j$,
\[
                      MJ_{\cdot e}=t^{c_e}f_i f_j(\ee_j-\ee_i).
\]
\end{claim}
\begin{proof}
We compare the kernel vectors before and after changing $x_e$ to $x_e+1$. The matrix $A$ becomes $A+E$, where $E_{ij}=t^{c_e}$, $E_{ji}=-t^{c_e}$ and all other entries vanish. The vector $f$ becomes $f+g_{\cdot e}$. Neither a matching missing $i$ nor one missing $j$ can use $e$, so $g_{ie}=g_{je}=0$. Thus $Eg_{\cdot e}=0$. Applying \cref{cl:kernel} twice gives
\[
  0=(A+E)(f+g_{\cdot e})-Af=Ag_{\cdot e}+Ef .
\]
Since $DJ_{\cdot e}=g_{\cdot e}$, we obtain
\[
 MJ_{\cdot e}=DAg_{\cdot e}=-DEf=t^{c_e}f_i f_j(\ee_j-\ee_i).
 \qedhere
\]
\end{proof}

\paragraph{Summing over a cut.}
The two nonzero entries in \cref{cl:change} cancel in a sum over a set of vertices unless the set contains just one endpoint. Each tree cut separates the endpoints of exactly one tree edge.

\begin{claim}\label{cl:det}
We have
\begin{equation}\label{eq:det-R}
                \ord\det R=a(T)-2P .
\end{equation}
\end{claim}
\begin{proof}
We multiply $R$ by a matrix that sums the rows of $M$ on one side of each cut. Keep the root $z$ and the cut matrix $S$ from \cref{sec:cut}. Add a first row to make the multiplier square,
\[
       Q=\begin{pmatrix}\ee_z\tr\\ SM\end{pmatrix},
       \qquad
       QR=\begin{pmatrix}1&J_{z\cdot}\\0&SMJ\end{pmatrix}.
\]
The zero column in the lower left follows from $M\one=0$. For a tree edge $e=ij$, $i<j$, the entry of $SMJ$ in row $h$ and column $e$ is
\[
               t^{c_e}f_i f_j\bigl(S_h(j)-S_h(i)\bigr).
\]
For $h\ne e$, deleting $h$ leaves $ij$ in the tree, so both endpoints are on the same side of the cut. For $h=e$ the difference is $\pm1$. Thus $SMJ$ is diagonal and $\ord\det(QR)=\sum_{e\in T}a_e$.

To compute $\det Q$, expand along its first row. Column $z$ of $S$ is zero, so deleting column $z$ from $SM$ gives $S'M_{\widehat z}$, where $S'$ is $S$ with column $z$ deleted. As in \cref{cl:cut}, $\det S'=1$. Hence
\[
   \det Q=(-1)^{1+z}\det(S')\det(M_{\widehat z})
          =(-1)^{1+z}\Bigl(\prod_v f_v\Bigr)^2
\]
by \eqref{eq:scaledpf}. Subtracting $\ord\det Q=2P$ from $\ord\det(QR)$ proves \eqref{eq:det-R}.
\end{proof}

\paragraph{How many changes can help?}
Every term in $\det R$ takes one entry from each tree-edge column, in distinct rows. Keeping those rows will also let us count improvements in \cref{sec:geelen}.

\begin{claim}\label{cl:rowbound}
There is an injection $\pi:T\to V(H)$ such that
\[
 2P-a(T)\ \le\ \sum_{e\in T}
           \bigl(p_{\pi(e)}-\ord g_{\pi(e)e}\bigr)
      \ \le\ \sum_v\Delta_v-\min_v\Delta_v .
\]
\end{claim}
\begin{proof}
Choose a nonzero term of least order in the determinant expansion. Its order is at most $\ord\det R$, since cancellation can only increase the order. Let $\pi(e)$ be the row chosen in column $e$ and let $u$ be the row chosen in the column of ones. The order of the term is
\[
   \sum_{e\in T}\bigl(\ord g_{\pi(e)e}-p_{\pi(e)}\bigr)
       \le a(T)-2P
\]
by \eqref{eq:det-R}. Negating gives the first inequality. Each summand after negation is at most $\Delta_{\pi(e)}$. The rows used by $\pi$ are exactly those other than $u$, so their bounds sum to $\sum_v\Delta_v-\Delta_u$.
\end{proof}

\begin{proof}[Proof of \cref{thm:gap}]
We combine the upper and lower bounds on the length of $T$, then bound each $\Delta_v$ by the error at $v$. By \cref{cl:upper}, $p_v-d_v\le 2P-\sum_{e\in T}a_e$ for every $v$. Taking the maximum proves the first inequality. The second follows from \cref{cl:rowbound}. Finally \eqref{eq:derivmin} gives $p_v-\ord g_{ve}\le p_v-d_v$ for every $e$. Since $p_v-d_v\ge0$, the same bound holds for $\Delta_v$. Summing over $v$ and using $\min_v\Delta_v\ge0$ gives the last inequality.
\end{proof}

\clearpage
\section{Computing the minimum cost}\label{sec:value}

\subsection{Signed costs and maximum cardinality}

\begin{lemma}\label{lem:reduce}
Both problems in \cref{thm:main} reduce in logarithmic space to minimum-cost perfect matching with nonnegative polynomially bounded costs on an even graph $G'$ with at most $2n$ vertices and $D(G')\le 2D(G)+2n$. The reduction works for both value and search.
\end{lemma}
\begin{proof}
We first remove negative costs by a uniform shift. For maximum matching we then charge a large penalty for each unmatched vertex.

Add a common $\tau\ge0$ to put all costs in $[0,C_{\mathrm{shift}}]$. Write $c$ for the shifted costs. This adds $k\tau$ to the cost of every matching of size $k$. For a perfect matching $k=n/2$ is fixed, so we subtract $n\tau/2$ from the shifted optimum when a perfect matching exists. Return the empty matching on the empty graph and report infeasibility on an odd number of vertices.

For maximum cardinality, take a second copy of the graph with all costs zero and join each vertex to its copy at cost $\Gamma_0=nC_{\mathrm{shift}}+1$. Every matching $M$ in the first copy extends to a perfect matching by using its copy and joining the exposed vertices to their copies. Conversely, in any perfect matching whose restriction to the first copy is $M$, exactly $n-2|M|$ edges join the copies. Its cost is therefore
\[
                           \Gamma_0(n-2|M|)+c(M).
\]
Since $0\le c(M)<\Gamma_0$, minimizing this expression first maximizes cardinality and then minimizes cost. From the optimum $V$ in the new graph we recover the size $k$ and the original cost as
\[
              k=\frac{n-\lfloor V/\Gamma_0\rfloor}{2},
              \qquad (V\bmod \Gamma_0)-k\tau .
\]
For search, output only the edges in the first copy. Each copy of a vertex gains one incident edge, so $D(G')\le 2D(G)+2n$. We can generate the new edges and costs by input scans and project the output as it is written.
\end{proof}

\subsection{An odd cycle and the block encoding}\label{sec:word}

From now on let $G$ denote the resulting perfect matching instance, with $n=2r\ge2$ vertices. Write $c_e$ for its nonnegative costs and let $C_0$ bound them, including the costs of any edges joining the copies in \cref{lem:reduce}. Add one extra vertex $z$ and an odd cycle through all $N=n+1$ vertices, using fresh edges of cost
\[
                              A_0=nC_0+1 .
\]
Call the graph $H$. Deleting any vertex leaves a path of cycle edges, and that path has a unique perfect matching. It is the unique maximum-cost perfect matching after the deletion, since every original edge costs less than a cycle edge. Its term of degree $rA_0$ cannot cancel if all labels are nonzero, so each $f_v$ is nonzero.

After deleting $z$, a perfect matching using only original edges costs at most $rC_0<A_0$. Any matching using a cycle edge costs at least $A_0$. Thus $d_z<A_0$ exactly when $G$ has a perfect matching, in which case $d_z$ is its optimum.

\paragraph{Recording the choice at several vertices.}
At each vertex, number the incident edges from one in input order, placing the two cycle edges last. To encode a matching, record the number of the selected edge at each vertex. Record zero at an unmatched or deleted vertex. Use
\[
 d(v)=\lceil\log_2(\deg_G(v)+3)\rceil
\]
bits per digit, taking $\deg_G(z)=0$. The extra two edge numbers cover the cycle. Group successive vertices into blocks, closing each block as soon as its width reaches $\theta=\lceil\log_2(N+1)\rceil$. Keep the final block even if shorter. Write $g$ for the number of blocks, $s$ for the maximum width and $U=2^s$. Then
\[
  s\le \theta+\max_v d(v)=O(\log n),\qquad
  g\theta\le\theta+\sum_v d(v)=O(n+D(G)).
\]

For a block $B$, form the integer $\sigma_B(e)$ by writing the number of $e$ at each of its endpoints in $B$ and zeros at the other vertices. Then
\[
                 \sigma_B(M)=\sum_{e\in M}\sigma_B(e)<U
\]
is exactly the string of digits of $M$ in $B$. There is no carry, since a vertex uses at most one edge. In particular, whether $M$ uses a given edge is determined by the code of any block containing an endpoint. We can obtain the digits, their positions and the codes of individual edges by input scans in logarithmic space.

\paragraph{Space for the words.}
In both algorithms at most $\mu=NU^2$ values of any one word will fail its test when the other words are fixed. Choose the least positive integer $\kappa$ with $2^\kappa>g\mu$. Each word has $2\kappa$ bits, so it can represent any integer in $[0,W)$, where $W=2^{2\kappa}$. Since $\kappa=O(\log n)=O(\theta)$, we have $W=n^{O(1)}$ and
\[
                        6\kappa g=O(g\theta)=O(n+D(G)).
\]

\subsection{Minimizing the sum of the orders}\label{sec:orders}

Extend $c_e$ to the new cycle edges by setting $c_e=A_0$ on each of them. Use \cref{lem:oracle} with $m=n$ and $C=A_0$. Fix a binary field $K=\F_q$ of polynomial size satisfying the lemma's inequality and $q>W$. \Cref{sec:main} gives one choice that works for all calls, including the queries in \cref{sec:search}. Map the $W$ possible word values injectively to nonzero field elements, by using the binary expansion of the word value plus one as coordinates in the polynomial basis. Let $\alpha_B$ be the image of the word at $B$. Different blocks may have identical words. Use edge labels
\[
 x_e=\prod_B\alpha_B^{\sigma_B(e)} .
\]
A matching $M$ now contributes the coefficient $\prod_B\alpha_B^{\sigma_B(M)}$ to its term in the Pfaffian. If we treat $\alpha_B$ as an indeterminate, distinct codes at $B$ give distinct powers of $\alpha_B$. At a particular field element two such powers can agree.

To compute $p_v$ we ask the oracle for the order of $\pf A_{\widehat v}$. Each numerical entry can be generated by summing $x_e t^{c_e}$ at the requested field point over the parallel edges of the specified pair. The input and the active words suffice for this scan, using logarithmic clean space.

How can the algorithm tell whether the current labels give the right costs? It computes the sum of the Pfaffian orders,
\[
                           P(\alpha)=\sum_v\ord f_v.
\]
A block fails the test if changing its word alone can strictly decrease $P$. We try all $W$ possible values.

\begin{lemma}\label{lem:roots}
Fix all words except one. At most $N(U-1)$ values of this word fail the test. If all blocks pass, $p_v=d_v$ for every $v$.
\end{lemma}
\begin{proof}
With the other words fixed, we first show that a single value of the word at $B$ minimizes $\ord f_v$ for every $v$ at once. We then group matchings by their codes to check the hypothesis of \cref{lem:local}.

For the chosen block $B$, replace $\alpha_B$ by an indeterminate $X$. For each deletion $v$, collect matchings with the same code at $B$ to write
\[
              F_v(X,t)=\sum_{j=0}^{U-1}X^j F_{v,j}(t),
              \qquad m_v=\min_j\ord F_{v,j}.
\]
The cycle ensures $m_v$ is finite. No choice of $X$ can give an order below $m_v$. To get a larger order, $X$ must be a root of
\[
          [t^{m_v}]F_v(X,t)=\sum_{j=0}^{U-1}X^j[t^{m_v}]F_{v,j}(t).
\]
At least one coefficient on the right is nonzero by the definition of $m_v$. The polynomial has degree at most $U-1$, so at most $U-1$ field elements are exceptional for this deletion.

Over all $N$ deletions at most $N(U-1)$ field elements are exceptional. The $W$ word values map to distinct elements, and
\[
                  W=2^{2\kappa}>2^\kappa>gNU^2\ge N(U-1).
\]
Thus at least one word avoids every exceptional set and attains all $m_v$ at once. The minimum possible sum is therefore $\sum_v m_v$. A word attains this sum only if it attains each $m_v$, since none of the orders can be smaller. In particular, every word that fails the test is exceptional for at least one deletion, proving the count.

Suppose now that all blocks pass. For an edge $e$, choose a block $B$ containing one of its endpoints. Write $I_e$ for the codes at $B$ whose digit at that endpoint selects $e$. A matching uses $e$ exactly when its code belongs to $I_e$. Restoring the factor $x_e$ removed by differentiation, we have
\begin{equation}\label{eq:select}
                   x_e g_{ve}=\sum_{j\in I_e}\alpha_B^j F_{v,j}(t).
\end{equation}
Since $B$ passes, $m_v=p_v$ for this block. Every term on the right has order at least $m_v$ and $x_e\ne0$, so $\ord g_{ve}\ge p_v$. This holds for every $v,e$, and \cref{lem:local} gives $p_v=d_v$ for every $v$.
\end{proof}

The machine tests a word by evaluating the Pfaffian orders at each candidate value. It never stores a polynomial in $X$ or enumerates the matchings of a given code.

\newpage
\begin{lemma}[Minimum cost]\label{lem:value}
Let $G$ have an even number $n$ of vertices and nonnegative, polynomially bounded integer costs. Given the oracle of \cref{lem:oracle}, we can compute the minimum cost of a perfect matching or report infeasibility in deterministic polynomial time. In addition to the oracle's space, we use $O(\log n)$ clean bits and $6\kappa g=O(n+D(G))$ catalytic bits, which we restore.

For $n\ge2$, suppose each block has a choice of $W$ distinct nonzero field elements, where $W>N(U-1)$. Any assignment passing all block tests gives the answer directly. If $p_z<A_0$ the optimum is $p_z$, and otherwise no perfect matching exists.
\end{lemma}
\begin{proof}
We use \cref{lem:exchange} to obtain a passing assignment, either in the active words or in the space freed by compression. For the empty graph return zero. Otherwise, \cref{lem:roots} shows that every passing assignment gives $p_z=d_z$. Its proof uses only $W>N(U-1)$ distinct nonzero choices. The comparison with $A_0$ now follows from \cref{sec:word}.

For the algorithm take $W=2^{2\kappa}$ as in \cref{sec:word}. By \cref{lem:roots}, each block has at most $N(U-1)\le\mu$ failing values. We test a block by scanning the $W$ choices and computing $P$ for each, one deletion at a time. Outside the oracle we store a constant number of counters, field elements and partial sums, each of $O(\log n)$ bits. Since $2^\kappa>g\mu$, we can apply \cref{lem:exchange}.

If all active words pass, use their value of $p_z$. If compression frees $2\kappa g$ bits, use them to store a fresh assignment of $g$ words, initially all zero as bit strings. Whenever a trial lowers $P$, keep it and restart the scan. The cycle guarantees $0\le P\le NrA_0$, and each improvement lowers this integer by at least one. Thus after polynomially many trials all blocks pass. In either case save the answer in clean space while undoing the replacements. The $3g$ active and reserve words occupy $6\kappa g$ bits in total.
\end{proof}

\begin{remark}[Rate of convergence]\label{rem:rate}
For correctness we may keep the first trial that lowers $P$. How many replacements suffice if we try every block and keep the change that lowers $P$ the most?

Write $\Phi=\sum_v(p_v-d_v)$ for the total error. By \cref{thm:gap},
\[
 \frac{\Phi}{N}\le\max_v(p_v-d_v)
    \le \sum_v\Delta_v-\min_v\Delta_v
    \le (N-1)\max_v\Delta_v .
\]
If $\Phi>0$, some vertex $u$ and tree edge $e$ therefore satisfy $p_u-\ord g_{ue}\ge\Phi/(N(N-1))$. Choose a block containing an endpoint of $e$. In \eqref{eq:select} for $v=u$, at least one summand must have order at most $\ord g_{ue}$, since $x_e$ is nonzero. Thus $m_u\le\ord g_{ue}$. The simultaneous minimum in the proof of \cref{lem:roots} lowers $p_u$ to $m_u$ without increasing any other order.

The best replacement lowers $\Phi$ by at least as much. As $\sum_v d_v$ is constant, the machine can choose this replacement by comparing only $P$. After $k$ such steps the error is at most
\[
        NrA_0\left(1-\frac1{N(N-1)}\right)^k
          \le NrA_0\,\exp\left(-\frac{k}{N(N-1)}\right).
\]
Once this is less than one, the integral error is zero. Hence $O(N^2\log(2+NrA_0))$ successful replacements suffice.
\end{remark}

\clearpage
\begin{example}[Two successive improvements]\label{ex:trace}
On the graph in \cref{fig:squares}, list the edges of each square in cyclic order starting with $12$ and $56$, followed by the two joining edges. Add the cost-nine cycle of \cref{sec:overview}. The digits in order $1,\ldots,8,z$ form blocks $12,34,56,78,z$. Each original vertex has three bits. Within a pair give the first vertex the low three bits.

Start with all words zero, hence all labels one. Vary the label $X$ of block $12$. After deleting $5$, the two cost-nine completions use $12,34$ and $14,23$, respectively, on the left. Their codes at $12$ are $1+8\cdot1=9$ and $2+8\cdot2=18$. Thus the coefficient of $t^9$ is $X^9+X^{18}$. The same change leaves the four minimum-cost terms at $z$ paired according to the two choices on the right square. Varying the label $Y$ of block $56$ next makes the constant coefficient there
\[
                      (X^9+X^{18})(Y^9+Y^{18}).
\]
The first change lowers the sum $P$ even though $p_z$ stays at two. The second change reveals the true minimum in $H-z$.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Labels varied & $p_z$ & $p_1$ & $p_2$ & $p_3$ & $p_4$ & $p_5$ & $p_6$ & $p_7$ & $p_8$ & $P$\\
\midrule
None & 2 & 10 & 10 & 10 & 10 & 18 & 18 & 11 & 18 & 107\\
$X$ & 2 & 10 & 10 & 10 & 10 & 9 & 9 & 9 & 9 & 78\\
$X$, then $Y$ & 0 & 10 & 10 & 10 & 10 & 9 & 9 & 9 & 9 & 76\\
\bottomrule
\end{tabular}
\end{center}
To compute a row, enumerate the matchings after each deletion and cancel equal monomials in pairs. By the proof of \cref{lem:roots}, we can choose a single $X$ that attains every order in the second row. In particular $X^9+X^{18}\ne0$. We can then choose $Y$ to make the displayed product nonzero while keeping $p_v=d_v$ for $v\ne z$.
\end{example}

\section{Isolating a minimum-cost matching}\label{sec:search}

\Cref{lem:value} gives us the minimum cost. To recover a matching, we will use two minimum-cost queries per block to test whether optimal matchings agree at every vertex in that block. We use the isolation argument of Mulmuley, Vazirani and Vazirani~\cite{MVV} and the catalytic search-to-decision strategy of Arvind, Chakraborty and Datta~\cite[Theorem 3.3]{ACD}.

First use \cref{lem:value} to check feasibility and save the optimum cost. If $G$ has a perfect matching, reserve a separate region of the catalytic tape for a second application of \cref{lem:exchange}. Keep the same blocks, but assign weights only to the edges of $G$. Write $\beta_B\in[0,W)$ for the integer stored in the new word for block $B$. Give edge $e$ weight $w_e$ and write $w(M)=\sum_{e\in M}w_e$, where
\[
           w_e=Lc_e+\sum_B\beta_B\sigma_B(e),
           \qquad L=gWU .
\]
For a perfect matching $M$ the secondary cost is $\sum_B\beta_B\sigma_B(M)$. Each of its $g$ summands is less than $WU$, so the total lies in $[0,L)$. A difference of one in the input cost gives a difference of $L$ in the first term of $w(M)$. Thus the secondary costs can break ties only between matchings of the same input cost.

\newpage
\paragraph{Testing a block with two queries.}
A block fails the isolation test if two $w$-optimal matchings have different codes at that block. Let $V$ be the optimum under $w$. Let $\ell_B,h_B$ be the smallest and largest codes there among the optima. To recover both extremes, consider the two new costs of an arbitrary perfect matching $M$,
\begin{align*}
 \sum_{e\in M}\bigl(Uw_e+\sigma_B(e)\bigr)
        &=Uw(M)+\sigma_B(M),\\
 \sum_{e\in M}\bigl(Uw_e+U-\sigma_B(e)\bigr)
        &=Uw(M)+rU-\sigma_B(M).
\end{align*}
In the second query we subtract the code to favor larger codes. Adding $U$ to each edge keeps its cost nonnegative, and every perfect matching contains exactly $r$ edges. Thus the added cost is the same $rU$ for every $M$.

A unit increase in $w(M)$ raises $Uw(M)$ by $U$, whereas changing a code can save at most $U-1$. Both queries therefore select $w$-optimal matchings. Among these the first minimizes the code and the second maximizes it. Writing $\operatorname{opt}$ for the minimum under the indicated edge costs, we obtain
\begin{align*}
 \operatorname{opt}(Uw_e+\sigma_B(e)) &= UV+\ell_B,\\
 \operatorname{opt}(Uw_e+U-\sigma_B(e)) &= UV+rU-h_B .
\end{align*}
The first answer modulo $U$ gives $\ell_B$, and the negative of the second modulo $U$ gives $h_B$. Thus we can test whether $\ell_B=h_B$ without a separate query for $V$.

\paragraph{Counting the ties.}
Fix all words except $\beta_B$. For each code $j$ that occurs at $B$, let $b_j$ be the minimum weight of a perfect matching with that code when $\beta_B=0$. Setting $\beta_B$ adds $j\beta_B$ to every such matching, so the minimum weight in the group is $b_j+j\beta_B$. Distinct codes give distinct slopes, so each pair of lines can tie for at most one value of $\beta_B$. There are at most $U$ lines, and fewer than $U^2$ values can fail the test. This gives the bound we need to apply \cref{lem:exchange} to the isolation tests.

\begin{lemma}[Search]\label{lem:search}
Under the hypotheses of \cref{lem:value}, we can find a minimum-cost perfect matching or report infeasibility in deterministic polynomial time. Beyond the space for one call to \cref{lem:value}, we use $O(\log n)$ clean bits and $6\kappa g=O(n+D(G))$ catalytic bits, which we restore.

For $n\ge2$ and any positive integer $W$, suppose $G$ has a perfect matching and all isolation tests pass. The common block codes returned by the queries then specify the unique $w$-optimal perfect matching. It has minimum input cost.
\end{lemma}

We describe the two outcomes of \cref{lem:exchange} separately.

\subsection{Case 1: isolation}\label{sec:isolate}

All blocks pass the test. Every $w$-optimal matching therefore has the same code at each block. Since the digits specify the edge at every vertex, there is a unique $w$-optimal matching. It minimizes the input cost by the choice of $L$. Repeat the first query at each block to read its common code, and output each selected edge at its smaller endpoint.

\begin{example}[Dependence on the tape]\label{ex:unstable}
List the edges of a zero-cost four-cycle as $12,23,34,14$. Each original vertex forms a block by itself. Setting only $\beta_{\{1\}}=1$ and the remaining words to zero favors $12,34$. Setting only $\beta_{\{3\}}=1$ favors $23,14$. Each choice makes the optimum unique, so both pass the first scan.
\end{example}

\subsection{Case 2: self-reduction}\label{sec:self}

The $2\kappa g$ bits freed by compression suffice for an $n$-bit mask of surviving vertices, since $\kappa\ge s$ and $gs\ge N$. At the first surviving vertex, try each incident edge $e=ij$ to another survivor. With $R$ the current induced graph, take the first feasible choice satisfying
\[
             c_e+\operatorname{opt}(R-\{i,j\})=\operatorname{opt}(R).
\]
An optimum of $R$ contains an edge at $i$. Removing that edge must leave an optimum on the remaining vertices, since any cheaper completion would improve the optimum of $R$. Thus the scan always finds an edge satisfying the equality.

Output the chosen edge, delete both endpoints and repeat. If $M'$ denotes the edges already written, each step preserves
\[
                         c(M')+\operatorname{opt}(R)=\operatorname{opt}(G).
\]
This holds initially because $M'$ is empty. At the end $R$ is empty and has value zero, so the output is optimal. We need only the mask to continue the computation.

For each smaller graph, we call only the value procedure. Keep the original blocks and digit widths, giving absent vertices zero digits. On each nonempty residual graph draw a fresh cycle through the survivors and $z$. Each surviving vertex still gains just two edges. Use the original size bounds for fields, words and loop limits.

\subsection{Correctness and space}

\begin{proof}[Proof of \cref{lem:search}]
We check that one region for the value procedure suffices in both cases. The initial value query handles infeasibility and the empty graph directly. For a feasible nonempty graph, the argument in \cref{sec:isolate} proves the assertion about passing assignments for any $W$, since the total secondary weight is less than $L=gWU$.

For the algorithm choose $W=2^{2\kappa}$. Fewer than $U^2\le\mu$ values fail any one isolation test, so \cref{lem:exchange} either supplies a passing assignment or frees enough bits for the mask in \cref{sec:self}. Each test makes two value queries. Self-reduction deletes two vertices at each step and tries at most all incident edges. Thus the number of calls is polynomial.

We output the matching before undoing the replacements. Each value query restores its own tape region and returns the same optimum for every initial tape. Hence the search procedure can reconstruct each list of failing values when undoing a replacement. Apart from logarithmic counters and costs, only the $3g$ words of the second application of \cref{lem:exchange} need separate space. They occupy $6\kappa g$ bits, including the mask when needed.
\end{proof}

\clearpage
\part{Implementing the Pfaffian-order oracle}

In \cref{sec:walk} we reduce the computation of Pfaffian orders to matrix powering. \Cref{sec:formula} shows how to evaluate the powers within the space bound of \cref{lem:oracle}.

\section{Pfaffian orders via walks}\label{sec:walk}

What do walks have to do with matchings? A walk can use two edges incident to a vertex, while a matching can use at most one. In characteristic two, the two orders of choosing distinct edges at a vertex give equal terms that cancel. We use this cancellation to express the matching polynomial, up to the degree we need, as a product of sums over walks. For an earlier walk expansion of the Pfaffian see Mahajan, Subramanya and Vinay~\cite{MSV} and the survey of Rote~\cite{Rote}. Here the characteristic-two recurrence uses just one extra row and column for a sink. For a catalytic approach via determinants see Chakraborty, Datta and Shandilya~\cite{CDS}.

\paragraph{Separating the matching sizes.}
Let $A(t)$ have order $m=2r$ as in \cref{lem:oracle}. For $r\ge1$ set $\Lambda=rC+1$ and $Y=t^\Lambda A(t)$. For a vertex set $I$ let $Z(I)$ be the sum, over all matchings on $I$, of the products of their entries in $Y$. The empty matching contributes one. A matching of size $j$ contributes only in degrees $j\Lambda$ through $j\Lambda+jC$. When $j<r$,
\[
             j\Lambda+jC\le(r-1)\Lambda+rC=r\Lambda-1 .
\]
Thus only perfect matchings contribute in degrees $r\Lambda$ through $r\Lambda+rC$ on the full vertex set. These coefficients are exactly those of $\pf A(t)$, shifted by $r\Lambda$.

\begin{claim}[Recurrence]\label{cl:recurrence}
For $v\in I$ put $D_v=Z(I-\{v\})$. Let $D=(D_v)_{v\in I}$ and let $Y_I$ be the principal submatrix on $I$. Then
\[
                       D=Z(I)\one+Y_I D .
\]
\end{claim}
\begin{proof}
We split the matchings according to the edge at $v$ and pair off the extra terms that arise when we replace a two-vertex deletion by a one-vertex deletion. A matching either misses $v$ or matches it to some $u$, so
\[
                 Z(I)=D_v+\sum_{u\in I-\{v\}}Y_{vu}Z(I-\{u,v\}).
\]
We can replace $Z(I-\{u,v\})$ by $D_u$ in this sum. To see what this adds, split the matchings of $I-\{u\}$ according to whether they cover $v$. Those missing $v$ give the original term. Those matching $v$ to some $w$ give the extra sum
\[
       \sum_{u\in I-\{v\}}\ \sum_{w\in I-\{u,v\}}
             Y_{vu}Y_{vw}Z(I-\{u,v,w\}).
\]
Swapping $u$ and $w$ pairs equal summands without fixed points. They cancel in characteristic two, leaving $Z(I)=D_v+\sum_{u\ne v}Y_{vu}D_u$. Since subtraction agrees with addition and $Y_{vv}=0$, solving for $D_v$ gives row $v$ of the claimed identity.
\end{proof}

\paragraph{One factor per starting vertex.}
Put $I_i=\{i,\ldots,m\}$ and $I_{m+1}=\varnothing$. For $i<m$, set $I=I_{i+1}$ and let $Y_{i,I}$ be the row of edges from $i$ into $I$. Define
\[
            F_i(t)=1+\sum_{k=0}^{r-1}Y_{i,I}Y_I^k\one,
            \qquad F_m(t)=1 .
\]
The constant one is the weight of the empty walk at $i$. The term indexed by $k$ sums the weights of walks that start at $i$, step into $I$ and take $k$ more steps inside $I$.

\begin{claim}[Product formula]\label{cl:walk-product}
We have
\[
           Z(I_1)\equiv\prod_{i=1}^m F_i(t)\pmod {t^{(r+1)\Lambda}} .
\]
In particular, for $0\le u\le rC$,
\begin{equation}\label{eq:walkcoeff}
            [t^u]\pf A(t)=[t^{r\Lambda+u}]\prod_{i=1}^m F_i(t).
\end{equation}
\end{claim}
\begin{proof}
We add the vertices in decreasing order and show that adding vertex $i$ multiplies the generating polynomial by $F_i$ up to the degree we need.

Fix $i<m$ and write $I=I_{i+1}$. Starting with $D$, substitute $Z(I)\one+Y_I D$ for the remaining occurrence of $D$ at each step, using \cref{cl:recurrence}. After $r$ steps,
\begin{equation}\label{eq:walkrem}
              D=Z(I)\sum_{k=0}^{r-1}Y_I^k\one+Y_I^rD .
\end{equation}
Every entry of $Y_I$ is divisible by $t^\Lambda$, so each term of $Y_I^rD$ contains a factor $t^{r\Lambda}$.

In a matching of $I_i$, vertex $i$ is unmatched or is matched into $I$. The latter case contributes $Y_{i,I}D$. Substituting \eqref{eq:walkrem} introduces the remainder $Y_{i,I}Y_I^rD$. The row $Y_{i,I}$ contributes one more factor of $t^\Lambda$, so this remainder is divisible by $t^{(r+1)\Lambda}$. Consequently
\begin{align*}
  Z(I_i)&=Z(I)+Y_{i,I}D\\
        &=Z(I)\left(1+\sum_{k=0}^{r-1}Y_{i,I}Y_I^k\one\right)
                +Y_{i,I}Y_I^rD\\
        &\equiv Z(I_{i+1})\,F_i(t)\pmod{t^{(r+1)\Lambda}},
\end{align*}
For $i=m$ the congruence holds because $Z(I_m)=Z(\varnothing)=F_m=1$. Iterating from $m$ down to $1$ gives the product formula. Its modulus suffices because the last degree contributed by perfect matchings is $r\Lambda+rC=(r+1)\Lambda-1$. Reading the coefficient at $r\Lambda+u$ gives \eqref{eq:walkcoeff}.
\end{proof}

\begin{example}[Walks on a four-vertex path]
Give edges $12,23,34$ weights $a,b,c$ respectively, each divisible by $t^\Lambda$. A walk starting at $1$ can stop immediately, go to $2$, or go on to $3$. For $r=2$ the product is
\[
   (1+a+ab)(1+b+bc)(1+c)\cdot 1
   \equiv 1+a+b+c+ac \pmod {t^{3\Lambda}}.
\]
The two-step walk of weight $ab$ cancels the choice of two one-step walks of weights $a$ and $b$. The same happens for $bc$. The disjoint edges of weight product $ac$ survive. This is exactly the term we need for perfect matching.
\end{example}

\pagebreak[3]
\begin{proof}[Proof of \cref{lem:oracle}]
We evaluate each factor in \cref{cl:walk-product} by matrix powering and recover the required coefficients by interpolation. For $r=0$ the empty Pfaffian has order zero.

\paragraph{Evaluating a walk sum.}
Each walk in $F_i$ starts at $i$, takes at most $r$ steps and visits only vertices larger than $i$ after the first step. Fix a field element $\alpha$. We construct a matrix $W_i$ with one extra index $s$ for a sink, so that $(W_i^{r+1})_{i,s}=F_i(\alpha)$.

Use transitions $u\to v$ of weight $Y_{uv}(\alpha)$ when $u\ge i$ and $v>i$. Add an edge of weight one from each vertex to $s$ and a loop of weight one at $s$. A walk of $k\le r$ steps contributing to $F_i$ extends uniquely to a walk of length $r+1$ ending at $s$. Take one step to $s$ and traverse the loop $r-k$ times. Conversely, the part before the first visit to $s$ recovers the original walk, with the same weight.

Compute each such entry by \cref{thm:product} and multiply the $m$ answers as they arrive. If $m<n$, pad $W_i$ with a disjoint zero block to dimension $n+1$. Then the field degree is logarithmic in the matrix dimension even on small instances.

\paragraph{Reading one coefficient at a time.}
At each field point we evaluate the full product, including terms of degree at least $(r+1)\Lambda$. To apply \cref{lem:extract} we must bound its degree before truncation. Each walk uses at most $r$ edges of degree at most $\Lambda+C$, so the product of $m$ factors has degree at most $mr(\Lambda+C)$. This is why \cref{lem:oracle} requires $q-1>mr(\Lambda+C)$.

For $u=0,\ldots,rC$, compute the right side of \eqref{eq:walkcoeff} by \eqref{eq:interp}. Return the first $u$ giving a nonzero coefficient, or infinity if there is none. All loops have polynomial length. Outside the matrix calls we keep only a constant number of counters and field elements. Each call to \cref{thm:product} uses matrices of order $O(n)$ and restores its own tape, so the claimed bounds follow.
\end{proof}

\section{Evaluating matrix formulas in small space}\label{sec:formula}

\subsection{The cost of evaluating a matrix product}\label{sec:vectors}

To evaluate $Q_k\cdots Q_1$, pad the product with identity matrices to the next power of two and form a balanced tree of ordered products. Its depth is $O(\log n)$ because $k$ is polynomial in $n$. A path to a leaf determines the index of the matrix there, so the formula satisfies the conditions of \cref{sec:bc}.

By \cref{lem:registers}, a single entry costs $3nb$ catalytic bits over $\F_{2^b}$. This proves \cref{thm:product} for $h=1$, both for products and for formulas. When $b=\Theta(\log n)$, even one vector is too large for the bound we want for $h>1$.

How can we store shorter vectors? To compute one bit of a matrix entry, we need just one coefficient of its polynomial representative modulo the defining polynomial of the field. We can interpolate over a smaller field if we keep the degrees small. The question is how many levels we can evaluate between reductions without making the formula too deep.

\subsection{Reducing the field degree one group of levels at a time}

\begin{lemma}\label{lem:field}
Let a matrix formula of depth $\delta=O(\log n)$ be given as in \cref{sec:bc} over $E=\F_2[X]/(f)$, $\deg f=b=O(\log n)$. For each $j<b$, its $j$th binary coordinate matrix has such a formula over a field of degree $O(\log(b+2))$. Its depth is $O(\delta+\log(b+2))$ and its matrix dimension is unchanged.
\end{lemma}

\begin{proof}
We will group several levels of the formula, interpolate once for the whole group, and pass only binary coordinates to the next group.

For a matrix $B$ write its representative and its binary coefficient matrices as
\[
        \widetilde B(X)=\sum_{t=0}^{b-1}X^t C_t(B).
\]
The degree of a matrix product is at most the sum of the degrees, since each entry is a sum of products. At an addition gate the degree is at most the larger of the two input degrees. We can therefore bound the degree before reduction modulo $f$ by counting the leaves of the expression. Expanding each gate separately can multiply the depth by $O(\log b)$, as in the simulation of Hrube\v{s} and Yehudayoff~\cite[Theorem~4.2]{HY}. We use evaluation and interpolation for a whole group of gates, as in the multiplication of field elements by polynomial evaluation~\cite{GJX}.

Set $s=\lceil\log_2\max(2,b)\rceil$, $R=2^s$. Let $F$ be the expression formed by the top $s$ levels of the formula, stopping at a leaf if we reach one sooner. It has at most $R$ inputs $B_1,\ldots,B_l$. Each $B_i$ is either an original leaf or the value of the subformula rooted there. Over $\F_2[X]$ form
\[
                    G(X)=F(\widetilde B_1(X),\ldots,\widetilde B_l(X)).
\]
Every entry has degree at most $d=R(b-1)$, by counting leaf occurrences. Reduction modulo $f$ gives the original answer. For example, to obtain the constant coordinate when $f=X^2+X+1$, an unreduced term in $X^2$ must contribute because $X^2$ reduces to $X+1$.

\paragraph{Recovering a single coordinate.}
Write $G_u=[X^u]G(X)$ and let $\rho_{ju}=[X^j](X^u\bmod f)$. The entries of $G_u$ and the scalar $\rho_{ju}$ are bits. Reducing $\sum_u X^u G_u$ modulo $f$ replaces each $X^u$ by its remainder, so the $j$th coordinate we want is $\sum_u \rho_{ju}G_u$.

Take $K=\F_q$ for the least power of two $q$ with $q-1>d$. Regard the bits of $G_u$ and $\rho_{ju}$ as elements of $K$. Applying \eqref{eq:interp} to each $G_u$ and interchanging the two finite sums gives
\begin{align*}
 C_j\bigl(F(B_1,\ldots,B_l)\bigr)
   &=\sum_{u=0}^d \rho_{ju} G_u\\
   &=\sum_{u=0}^d \rho_{ju}\sum_{\alpha\in K^\times}\alpha^{-u}G(\alpha)\\
   &=\sum_{\alpha\in K^\times}
           \left(\sum_{u=0}^d \rho_{ju}\alpha^{-u}\right)G(\alpha).
\end{align*}
Denote the scalar in parentheses by $c_{j,\alpha}$. Substituting the definition of $G$ gives the formula over $K$,
\begin{equation}\label{eq:field}
 C_j\bigl(F(B_1,\ldots,B_l)\bigr)
    =\sum_{\alpha\in K^\times} c_{j,\alpha}
       F\bigl(\widetilde B_1(\alpha),\ldots,\widetilde B_l(\alpha)\bigr).
\end{equation}
All coefficients of $G$ lie in $\F_2$, a subfield of both $E$ and $K$. This is why we can evaluate $G$ in $K$ even when $E$ does not embed in $K$.

\paragraph{Building the formula.}

For each evaluation point $\alpha$, copy $F$ and replace its $i$th input by the balanced sum
\[
            \widetilde B_i(\alpha)=\sum_{t=0}^{b-1}\alpha^t C_t(B_i).
\]
Obtain each $C_t(B_i)$ recursively, stopping at an original leaf by extracting a single bit per entry. Implement scalar multiplication by left multiplication by a scalar times the identity. This keeps every matrix $n$ by $n$.

\paragraph{Depth.}
The outer sum in \eqref{eq:field} has $q-1$ terms and the sum at a boundary input has $b$ terms. Since $R=2^s=O(b+1)$ and $d=R(b-1)$, the least permissible power of two satisfies $q=O((b+1)^2)$. Consequently $K$ has degree $O(\log(b+2))$. Balancing both sums, a path through one group uses at most
\[
           \lceil\log_2(q-1)\rceil+1+s+1+\lceil\log_2 b\rceil=O(s)
\]
levels, counting one multiplication for each scalar factor and at most $s$ original gates. All but the last group on a path consume $s$ original levels. Thus for $\delta>0$ the new depth is at most $O(s)\lceil \delta/s\rceil=O(\delta+\log(b+2))$. For $\delta=0$ we just extract one bit from a leaf.

\paragraph{Generating a leaf.}
We must be able to follow a path in the new formula without writing down the whole tree. Pad each balanced sum to a power of two with zero leaves. At the start of a group, keep the path to the current gate in the original formula and the requested coordinate $j$. If this gate is already a leaf, read the requested entry and return its $j$th bit. Otherwise the path through the group has three stages.
\begin{enumerate}
\item \emph{Choose the evaluation point.}
The path through the outer sum in \eqref{eq:field} selects $\alpha$. At the scalar multiplication, one branch leads to $c_{j,\alpha}I$ and the other enters the copy of $F$ for this $\alpha$.
\item \emph{Follow the original gates.}
For at most $s$ levels, append the successive left or right choices to the original path. The original gate procedure tells us which operation is present and whether we have reached a leaf early. At the boundary we have the path to a particular $B_i$.
\item \emph{Choose the next coordinate.}
The path through the sum for $\widetilde B_i(\alpha)$ selects $t$. At the product gate one branch leads to $\alpha^t I$. The other requests $C_t(B_i)$. On that branch keep the path to $B_i$, replace $j$ by $t$, and discard $\alpha$.
\end{enumerate}
A path can stop at any gate, including a padding leaf. For a scalar leaf we return zero off the diagonal. On the diagonal we compute the required power or $c_{j,\alpha}$, scanning $u$ while maintaining $X^u\bmod f$, $\alpha^{-u}$ and a running sum. When we enter the next group we never return to the previous one. Thus one original path, the current stage, and a constant number of indices and field elements suffice. They fit in $O(\log n)$ bits, and all scans take polynomial time.
\end{proof}

\newpage
\subsection{Iterating the reduction}

\begin{proof}[Proof of \cref{thm:product}]
We reduce the field degree $h-1$ times, then evaluate the resulting formula on three vectors. For $h=1$ we are done by \cref{lem:registers}. For $h>1$ request one binary coordinate and apply \cref{lem:field} a total of $h-1$ times. The first rewrite produces a matrix of zeros and ones. In a polynomial basis, the constant coordinate of either element equals the element itself. We therefore request the constant coordinate at every subsequent step.

Each rewrite leaves the matrix dimension $n$ unchanged and replaces a degree $b'$ by $O(\log(b'+2))$. Starting with $b=O(\log n)$, after $h-1$ rewrites we reach degree $O_h(\log^{(h)}n)$. By \cref{lem:field}, each step changes depth $\delta$ to at most $O(\delta+\log(b'+2))$. Since $b'=O(\log n)$ and $h$ is fixed, the final depth is $O_h(\log n)$. Composing the procedures that follow paths through the formulas requires only a constant number of logarithmic work tapes and takes polynomial time. Applying \cref{lem:registers} to the resulting formula gives a sequence of polynomial length. Its three vectors use $O_h(n\log^{(h)}n)$ bits and are restored after each coordinate. Assemble the answer in $b$ clean bits.
\end{proof}

\paragraph{Pfaffian and determinant coefficients.}
We can now recover any one coefficient, even when the input field is too small for the interpolation in \cref{sec:walk}.

\begin{corollary}\label{cor:coeff}
Let $A(t)$ be a square matrix of order $O(n)$ over $\F_{2^b}[t]$ with $b=O(\log n)$. Assume its entries have degree $n^{O(1)}$, their coefficients are accessible in logarithmic space and the field is given as in \cref{thm:product}. We can compute any specified coefficient of $\det A(t)$ within the time and space bounds of \cref{thm:product}. For even alternating $A(t)$ we can also compute any coefficient of $\pf A(t)$.
\end{corollary}
\begin{proof}
We first recover a Pfaffian coefficient over a sufficiently large field and then express a determinant as a Pfaffian. For an empty matrix the result is immediate. For an even alternating matrix of positive order, compute the specified coefficient by \eqref{eq:walkcoeff} and \eqref{eq:interp}, returning zero beyond the degree bound. If the field is too small, increase its binary degree to the least multiple of $b$ giving enough elements for interpolation. This still takes $O(\log n)$ bits per element. Enumerate the larger field to find a root of the input irreducible polynomial, which splits there since $b$ divides the new degree. Evaluation at the root embeds the input field. Scan each entry's coefficients in descending order and use Horner's rule on their images to evaluate it at a field point. Map the answer back by enumerating the input field. The required irreducible polynomials can be found by the trial divisions in \cref{sec:interp}.

For the determinant apply this procedure to the alternating matrix
$\left(\begin{smallmatrix}0&A\\ A\tr&0\end{smallmatrix}\right)$.
Its perfect matchings are permutations, and signs disappear in characteristic two, so its Pfaffian is $\det A$.
\end{proof}

\clearpage
\bookmarksetup{startatroot}
\section{Putting it together}\label{sec:main}

\begin{proof}[Proof of \cref{thm:main}]
We check how large the costs can become during search and how much space the algorithm uses when a search query calls the Pfaffian oracle. By \cref{lem:reduce} we may assume that we seek a perfect matching with nonnegative costs. We compute the optimum by \cref{lem:value} and recover a matching of that cost by \cref{lem:search}. Both algorithms use the oracle of \cref{lem:oracle}, which we implemented in \cref{sec:walk}.

\paragraph{Costs and field sizes.}
Let $n$ be the number of vertices and $C_0$ the cost bound after \cref{lem:reduce}. With $L=gWU$ as in \cref{sec:search}, we have $w_e<L(C_0+1)$ for every choice of the words. Both queries for any block therefore have edge costs at most
\[
                         C_1=UL(C_0+1)+U .
\]
The same bound covers the original and residual instances. Thus $nC_1+1$ bounds every cycle cost. Choose the field once using $q>W$ and the inequality of \cref{lem:oracle} at $m=n$ and $C=nC_1+1$. These bounds are polynomial and independent of the tape. During an oracle call the active words, any trial value and the set of surviving vertices remain fixed. An input scan with logarithmic work space can generate each numerical entry.

\paragraph{Space and restoration.}
When the search algorithm tests a block, it calls the value algorithm, which in turn calls the Pfaffian oracle. All three need separate tape regions during that call. \Cref{tab:space} lists their sizes. Here $m_0=n+1$ is the dimension of the walk matrix after padding, and $b_*$ is the final field degree.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Region & Bits & Contents during a matrix call\\
\midrule
Search & $6\kappa g$ & Integer weights, records and possibly a vertex mask\\
Value  & $6\kappa g$ & Words for labels, records and possibly a trial assignment\\
Arithmetic & $3m_0b_*$ & Three vectors over the final field\\
\bottomrule
\end{tabular}
\caption{The value and search procedures each use part of their own catalytic tape for the initialized bits in \cref{lem:exchange}.}\label{tab:space}
\end{table}

By \cref{lem:value,lem:search}, each of the two procedures uses $6\kappa g$ bits beyond its subroutine's space. The three arithmetic vectors are used for one matrix call at a time. Hence the total catalytic space is
\[
               12\kappa g+3m_0b_*
               =O_h\bigl(n\log^{(h)}n+D(G)\bigr),
\]
since $\kappa g=O(n+D(G))$, $m_0=O(n)$ and $b_*=O_h(\log^{(h)}n)$. \Cref{lem:reduce} preserves this bound up to a constant factor.

Each subroutine restores its region before returning, so the next call can reuse it. The value algorithm never calls the search algorithm. The nesting depth is constant, and each procedure uses $O_h(\log n)$ clean bits and makes polynomially many calls, including those that undo replacements. Thus both algorithms run in deterministic polynomial time and restore every bit of the catalytic tape.
\end{proof}

\section{A reduction to block lossy coding}\label{sec:lossy}

The compressor can save a bit whenever one word fails its test. The difficulty is to fit the data for all the minimum-cost queries into $O(n+D(G))$ bits. We use the same field labels for every query and test them again whenever the costs change.

\begin{proof}[Proof of \cref{cor:lossy}]
We will mark each word whose value can be compressed and show that any string with no marked word yields an answer to the matching problem.

Use the reductions of \cref{lem:reduce} to work with nonnegative costs on an even graph. Trivial instances can use a one-word compressor and a constant answer circuit. Keep the $g$ blocks, code bound $U$ and $N=n+1$ vertices from \cref{sec:word}. Our string consists of $g$ field words $\alpha$ and $g$ integer words $\beta$. For a fixed $\beta$ prepare $Q=1+2g$ cost functions on the reduced graph $G$ before adding the cycle,
\[
       c_e,\qquad Uw_e+\sigma_B(e),\qquad Uw_e+U-\sigma_B(e)
                 \quad(B=1,\ldots,g),
       \qquad w_e=gWU c_e+\sum_B\beta_B\sigma_B(e).
\]
Here $W$ denotes the number of possible values of one word. We choose a fresh word width for this reduction. Put
\[
 \mu=\max\{QN(U-1),U^2\},\quad
 \lambda_0=\lceil\log_2(2g+1)\rceil,\quad \lambda_1=\lceil\log_2(\mu+1)\rceil,
 \qquad \lambda=1+\lambda_0+\lambda_1 .
\]
Set $W=2^\lambda$. The width is $O(\log n)$ and $2g\lambda=O(n+D(G))$. Fix a common upper bound on the edge costs over all queries and all choices of words. Use this bound to choose one padding cycle cost and one binary field as in \cref{sec:word,sec:orders}. Use the same nonzero labels from $\alpha$ in every query.

\paragraph{Which words can we compress?}
Mark $\alpha_B$ if and only if some replacement of it alone lowers the sum of the Pfaffian orders for at least one of the $Q$ queries. Try every possible replacement. For fixed other words, the union bound over the $Q$ applications of \cref{lem:roots} gives at most $QN(U-1)$ marked values. Since $W> N(U-1)$, the second assertion of \cref{lem:value} applies to each query. If no field word is marked, the answers to all $Q$ queries are exact. In particular the first query decides feasibility and gives the input optimum when feasible.

Mark $\beta_B$ if and only if no field word is marked, the instance is feasible and the two queries for $B$ give different extreme codes. With the other words fixed, these marked values are a subset of the genuine ties between lines in \cref{sec:search}, hence fewer than $U^2$. When trying a different $\beta_B$, we must recheck the field words for the resulting costs. This is why a spurious tie due to cancellation never enlarges the list. If no word of either kind is marked, either the first query reports infeasibility or every isolation test passes. In the latter case \cref{lem:search} lets us read a minimum-cost perfect matching of $G$ from the common codes. Apply \cref{lem:reduce} to project its edges and recover the size and cost for the original instance.

\paragraph{Why every decoding failure gives a solution.}
For each position $i$, fix the other $2g-1$ words and list in increasing order the values that make position $i$ marked. Include a value whenever $i$ is marked, even if an earlier position is also marked. The list has at most $\mu$ entries.

If a word is marked, delete the first marked word. Output its position $i$ in $\lambda_0$ bits, its zero-based rank in the list for $i$ in $\lambda_1$ bits, and the remaining words in order. The output length is
\[
                  (2g-1)\lambda+\lambda_0+\lambda_1=2g\lambda-1 .
\]
If no word is marked, delete word one and use position one and rank zero.

The decoder knows the position and all the other words. It tries every candidate for the missing word, testing whether that position is marked in the completed string. It therefore reconstructs exactly the same list and can insert the candidate of the indicated rank. Use a fixed default for an invalid description. Every string with a mark is recovered exactly. Thus any decoding failure gives an unmarked string, on which the answer circuit succeeds.

\paragraph{Circuit depth.}
A logspace generator computes the blocks, field representation and tables for scalar operations. A function on a constant number of $O(\log n)$-bit arguments given by such a table has constant-depth polynomial-size circuits. An edge has nonzero codes in at most two blocks, those of its endpoints. Thus its weight and field label use only a constant number of scalar table lookups. Summing contributions of parallel edges is bitwise parity in the field. For matrix multiplication, compute each scalar product of two entries by lookup and sum the products in each output entry by parity. This gives constant threshold depth for one matrix multiplication and depth $O(\log n)$ for balanced products and powers. Compute the walk products in \eqref{eq:walkcoeff} simultaneously at all interpolation points and use \eqref{eq:interp} to read every coefficient in parallel. Selecting the first nonzero coefficient, summing polynomially bounded integers and counting marked values all have constant threshold depth. For the sums, one can count the bits of the unary expansions of the summands.

For each candidate value of a missing $\beta_B$, the circuit computes the resulting costs and tries every replacement of every field word in parallel. It marks the candidate only if the field words pass all tests, $G$ is feasible and the two extreme codes differ. When the field words pass, \cref{lem:roots} guarantees that the costs used to compare the codes are exact. The circuit handles all candidates in parallel, so these tests add only a constant number of stages of depth $O(\log n)$. Selecting the first mark, computing ranks, deleting or inserting a word and decoding the matching use comparisons, counts and selection among polynomially many strings. The output can specify the selected edges by an incidence vector. The whole construction has polynomial size and depth $O(\log n)$, with the gate indices and connections generated using logarithmic space. To compute the description itself in uniform $\cc{TC}^1$, request each output bit of this generator in parallel. Each request is a logspace decision problem. Repeated Boolean squaring of its configuration graph gives a logspace-uniform $\cc{AC}^1$ circuit.
\end{proof}

\clearpage
\section{Further applications}\label{sec:applications}

\subsection{A quantitative form of Geelen's theorem}\label{sec:geelen}

Geelen~\cite[Theorem 1.1]{Geelen} evaluates the Tutte matrix of an unweighted graph. He keeps track of its rank and the vertices whose deletion preserves that rank. We show how to read both from Pfaffian orders. The difference $2P-a(T)$ gives a lower bound on the number of edges on which a change can help.

Let $G$ be a simple graph on $n\ge2$ vertices and let $A$ be an evaluation of its Tutte matrix over a field with at least $n$ elements. Put
\[
       \rho=\rank A,\qquad X=\{v:\rank A_{\widehat v}=\rho\}.
\]
Let $\nu(G)$ be the maximum matching size. We want $\rho=2\nu(G)$ and $X$ to be exactly the vertices that can be left unmatched by a maximum matching. These are the rank and deletion set of the symbolic Tutte matrix~\cite{Tutte,Lovasz,Geelen}. Following Geelen, an \emph{improvement} increases $\rho$, or keeps $\rho$ fixed and strictly enlarges $X$ by inclusion.

Let $U$ consist of the vertices outside $X$ with a neighbor in $X$. Write $q$ for the number of connected components of $G[X]$, counting isolated vertices. Choose a spanning tree in each component and one edge from each vertex of $U$ to $X$.

\begin{theorem}\label{thm:geelen}
The integer
\[
                      n-\rho+|U|-q
\]
is nonnegative and vanishes exactly when both the rank and the deletion set are correct. At least this many of the chosen edges each admit an improvement by changing that edge alone. For each such edge one can use a value from any prescribed set of $n$ distinct field elements.
\end{theorem}

Geelen already observes that it suffices to test $O(n)$ edges~\cite[p.~63]{Geelen}. The bound here counts how many distinct edges must work within any choice above. Each change is made from the original evaluation. In related work, Pak~\cite[Theorem~1.4]{Pak} changes one coefficient to improve the ranks of a family of bordered matrices for skew-symmetric matrix completion over the rationals.

\begin{proof}
We complete the graph to make every deletion feasible, using a variable to count how many extra edges we need.

\paragraph{Encoding rank by the order.}
If $n$ is even, add an isolated vertex to $G$ and a zero row and column to $A$. The vertex count and $q$ both increase by one. The isolated vertex joins $X$, and neither $\rho$ nor $U$ changes. Write $N=2r+1$ for the resulting order, or $N=n$ if $n$ was odd. For the rest of the proof $X$ and $q$ include this extra vertex when present.

Give the original edges cost zero and retain their labels. Add an auxiliary edge of cost one between every pair, even pairs already joined. Give these edges independent indeterminates $y_{ij}$ as labels, working over the field of rational functions in them. Write $Y$ for the alternating matrix of these labels. For every even vertex set $I$,
\begin{equation}\label{eq:completion}
 \ord\pf\bigl(A[I]+tY[I]\bigr)=\frac{|I|-\rank A[I]}2 ,
\end{equation}
where brackets denote principal submatrices. To see this, expand the Pfaffian according to the matching of auxiliary edges used. Each such matching gives a distinct monomial in the $y_{ij}$. Its coefficient, up to sign and the power of $t$, is the Pfaffian on the uncovered vertices. The largest nonsingular principal submatrix of an alternating matrix has size equal to its rank~\cite[Lemma 2.1]{Geelen}. We can pair all remaining vertices by auxiliary edges. This proves \eqref{eq:completion}, including for $I=\varnothing$.

An alternating matrix has even rank, and deleting one row and column lowers it by at most two. Put $\eta=(N-1-\rho)/2$. We obtain
\[
      p_v=\eta+\mathbf{1}_{v\notin X},
      \qquad d_v=r-\nu(G-v).
\]
Here $G$ includes the isolated vertex if added. The minimum of the $p_v$ is $\eta$ since some largest nonsingular principal submatrix omits a vertex. The minimum of the $d_v$ is $r-\nu(G)$ since a maximum matching on an odd graph misses a vertex. Each list has only its minimum and possibly the next integer. Thus the lists agree exactly when the two minima and their sets of minimizers agree, as required.

\paragraph{Computing the tree length.}
Subtract $2\eta$ from every edge length. The edges of length zero are precisely the original edges inside $X$. Use the chosen forest there. At length one, join its $q$ components by $q-1$ auxiliary edges within $X$ and use the chosen edges to $U$. Each remaining vertex has no incident edge of length below two. Attach it by an auxiliary edge to $X$ of length two. This is Kruskal's algorithm with a choice of ties. Writing $W=V(G)\setminus(X\cup U)$, we have
\begin{align*}
  a(T)&=2\eta(N-1)+(q-1)+|U|+2|W|,\\
  2P&=2N\eta+2|U|+2|W|,\\
  2P-a(T)&=N-\rho+|U|-q .
\end{align*}
Now \cref{thm:gap} and \eqref{eq:criterion} prove the assertions about the sign and equality.

\paragraph{Counting improvements.}
In \cref{cl:rowbound} no auxiliary edge gives a positive summand. Differentiating in $y_{ij}$ keeps a subset of distinct monomials and removes their common factor $y_{ij}$, so the order cannot drop. For an original edge $ij$ and $v\notin\{i,j\}$ the derivative is, up to sign, the Pfaffian after deleting $v,i,j$. By \eqref{eq:completion},
\[
 p_v-\ord g_{v,ij}
   =1+\frac{\rank A[V(G)\setminus\{v,i,j\}]-\rank A_{\widehat v}}2\le1 .
\]
Consequently at least $2P-a(T)$ distinct original tree edges give a positive summand.

Fix one such edge and hold the other labels fixed. For each deletion write its Pfaffian as $B(t)+x_e C(t)$. The coefficient of $t^{\min(\ord B,\ord C)}$ is a nonzero affine polynomial in $x_e$. At most one proposed value makes it zero. Deleting either endpoint makes the label irrelevant. There are at most $N-2<n$ excluded values in total. A remaining value minimizes every order simultaneously and strictly lowers the order of the witnessing deletion. If the minimum drops then the rank rises. Otherwise all previous minimizers stay and a new one joins $X$. The isolated vertex, when present, always belongs to $X$, so the improvement persists on removing it.
\end{proof}

\paragraph{When is the bound tight?}
On a connected graph with all labels zero, $X=V(G)$ and $\rho=0$. The bound is $n-1$, which accounts for every edge of the chosen spanning tree. It can also be strict. Order the vertices of $K_{2,2}$ by side and give all edges label one. The $2$ by $2$ matrix between the sides has rank one, so $\rho=2$ and $X=V(G)$. The bound is one. Changing any entry of that matrix to zero makes it nonsingular, so all three edges of any spanning tree work.

The lower bound can also be attained when all labels are nonzero and only one edge of the tree works. Take two triangles $123$ and $456$ with the four edges between $\{1,2\}$ and $\{4,5\}$. Set all upper triangular edge labels to one over $\F_7$. On each triangle the vector $(1,-1,1)$, extended by zero outside it, lies in the kernel. The principal submatrix on $\{2,3,5,6\}$ is nonsingular, so $\rho=4$. Each vertex has a nonzero coordinate in some kernel vector, so deleting it preserves the rank. Thus $X=V$, $q=1$ and the bound is one.

Every perfect matching uses exactly one edge between the triangles. With the four labels on those edges fixed at one, the Pfaffian factors as
\[
                (x_{23}-x_{13})(x_{56}-x_{46}).
\]
Changing any one label inside a triangle leaves the other factor zero. Since $X=V$, only a rank increase could help. On the other hand, setting any one label between the triangles to zero removes exactly one term of value $\pm1$ from the Pfaffian and raises the rank to six. Choose a spanning tree with just one edge between the triangles.

\paragraph{Why the field size matters.}
The conclusion can fail over a smaller field. Over $\F_2$ take the five edges $12,14,15,23,34$, all with label one except $x_{34}=0$. The rank is four and $X=\{4,5\}$, whereas a maximum matching can leave any of $2,4,5$ unmatched. Flipping the labels individually in the order listed gives the pairs $(\rho,X)$
\[
 (4,\{4,5\}),\quad (4,\{4\}),\quad (4,\{5\}),\quad
 (2,\{2,3,4,5\}),\quad (4,\{2,4\}).
\]
None is an improvement. In particular, gaining vertex $2$ at the cost of losing vertex $5$ does not enlarge $X$ by inclusion.

\paragraph{One order versus all orders.}
In the weighted problem a related difficulty arises over small fields. In $K_5$ over $\F_2$ take every label equal to one and every cost zero except $c_{45}=1$. The orders are $(1,1,1,0,0)$. Setting $x_{14}=0$ gives $(1,0,0,0,\infty)$. After deleting $5$ the two remaining matchings with nonzero labels both have cost zero and cancel. The next theorem measures how much we can lower a single order. To avoid increasing any of the others the algorithm uses the larger choice of labels in \cref{lem:roots}.

\clearpage

\subsection{Changing a label and inserting an edge}\label{sec:insert}

How much can changing one label help? We bound the orders after \emph{three} deletions. When the original orders are correct the bounds agree, giving an exact test for inserting edges.

Return to $H$ and $T$ of \cref{sec:tree}. For $i\ne j$ let $b_{ij}$ be the largest length on the path from $i$ to $j$ in $T$. This is the smallest possible maximum length on any such path, by the cut property of a minimum spanning tree. Put
\[
 p_{vij}=\ord\pf A_{\widehat{vij}},\qquad
 \widehat b_{ij}=p_i+p_j+\max_{v\notin\{i,j\}}(p_v-p_{vij}),
 \qquad \Delta=\max_v\Delta_v ,
\]
where $A_{\widehat{vij}}$ omits all three vertices. An infinite $p_{vij}$ contributes $-\infty$ to the maximum. For an edge $e=ij$ the derivative at $v$ has order $c_e+p_{vij}$ if $v$ is neither endpoint. Thus the largest decrease of any one order obtainable by changing $x_e$ is $\max(0,\widehat b_{ij}-a_e)$. We allow other orders to increase.

\begin{theorem}\label{thm:path}
For every pair of distinct vertices,
\[
                        b_{ij}\le\widehat b_{ij}\le b_{ij}+\Delta .
\]
In particular, the largest decrease of any one order obtainable by changing one label can be attained on an edge of any minimum spanning tree.
\end{theorem}
\begin{proof}
For the lower bound we sum over a cut separating $i$ and $j$. For the upper bound we add the contributions along the path between them.

Temporarily add an edge $ij$ of cost and label zero. Its label leaves $A$ unchanged. Divide its column in \cref{cl:change} by $f_i f_j$, choosing the sign for the direction from $i$ to $j$. This gives a vector $h^{ij}$ satisfying
\[
       Mh^{ij}=\ee_j-\ee_i,\qquad h^{ij}_i=h^{ij}_j=0,\qquad
       h^{ij}_v=\frac{\pm\pf A_{\widehat{vij}}}{f_v f_i f_j}
                 \quad(v\ne i,j).
\]
In particular $h^{ij}\ne0$, so $\widehat b_{ij}=-\min_v\ord h^{ij}_v$ is finite.

Remove a longest edge of the path in $T$ and let $S$ be the side containing $i$. Every original edge across this cut has length at least $b_{ij}$. The temporary edge contributes zero to $M$. Consequently every entry of the row $\one_S\tr M$ has order at least $b_{ij}$. For a column outside $S$ the sum uses only crossing edges. For a column inside $S$, use the zero column sum to write it as the negative of the sum outside $S$. Since $\one_S\tr Mh^{ij}=-1$, we get $0\ge b_{ij}-\widehat b_{ij}$.

For the reverse bound, orient the path from $i$ to $j$. Adding the equations along the path cancels each intermediate vertex,
\[
   h=\sum_{xy\text{ on the path}}h^{xy},
   \qquad Mh=\sum_{xy\text{ on the path}}(\ee_y-\ee_x)
             =\ee_j-\ee_i=Mh^{ij}.
\]
By \eqref{eq:zero-sums} and the nonsingular minor in \eqref{eq:scaledpf}, the kernel of $M$ consists of constant vectors. Since $h^{ij}_i=0$, we get $h^{ij}_v=h_v-h_i$. Every summand in this difference has order at least $-\max_{xy\text{ on the path}}\widehat b_{xy}$. Hence
\[
      \widehat b_{ij}\le\max_{xy\text{ on the path}}\widehat b_{xy}
                          \le b_{ij}+\Delta .
\]
For the last inequality, a path edge $e=xy$ satisfies $\widehat b_{xy}\le a_e+\Delta$ by the definition of $\Delta$. For any edge $e=ij$ the one-edge path gives $b_{ij}\le a_e$, so $\widehat b_{ij}-a_e\le\Delta$. The tree itself attains $\Delta$ by definition.
\end{proof}

\clearpage
\paragraph{When all deletion orders are correct.}
Suppose $p_v=d_v$ for all $v$. Let $d_{vij}$ denote the optimum after deleting $v,i,j$, with value $\infty$ if infeasible. For each pair put $\tau_{ij}=b_{ij}-d_i-d_j$.

\begin{corollary}\label{cor:insert}
For every pair of distinct vertices,
\[
 \tau_{ij}
    =\max_{v\ne i,j}(d_v-p_{vij})
    =\max_{v\ne i,j}(d_v-d_{vij}).
\]
An old edge $e=ij$ belongs to an optimal matching of at least one deletion if and only if $c_e=\tau_{ij}$. A set $F$ of new edges, including parallel copies, leaves every optimum value unchanged if and only if each new $e=ij$ has cost at least $\tau_{ij}$.

More precisely, let $s_e=\max(0,\tau_{ij}-c_e)$ for each new edge. Write $d'_v$ for the new optima and let $T'$ be a minimum spanning tree of $H+F$ in lengths $a_e=c_e+d_i+d_j$ formed from the \emph{old} optima. For nonempty $F$,
\[
  \max_{e\in F}s_e\ \le\ \max_v(d_v-d'_v)
         \ \le\ a(T)-a(T')\ \le\ \sum_{e\in F\cap T'}s_e .
\]
\end{corollary}
\begin{proof}
We first vary the labels, then use zero labels to insert a whole set of edges at once. Since $\Delta=0$, \cref{thm:path} gives the first equality. Replace all edge labels by independent indeterminates. Distinct matchings now have distinct monomials, so every order equals the corresponding optimum, even after three deletions. All edge lengths have stayed the same. Applying the first equality again gives the second. The original orders satisfy $p_{vij}\ge d_{vij}$. Since the two maxima agree and are finite, a vertex attaining the first maximum must have $p_{vij}=d_{vij}$, even if other triple deletions suffer cancellation.

Among matchings missing $v$ that use a specified edge $e=ij$, the minimum cost is $c_e+d_{vij}$. Minimizing the excess over $d_v$ for $v\notin\{i,j\}$ therefore gives $c_e-\tau_{ij}$. This proves the assertion about old edges. For a single new edge $e$, the largest improvement among all deletions is exactly $s_e$. Every matching available after one insertion is still available after all of $F$ is inserted.

To bound the joint improvement, give every new edge label zero. All observed orders remain $p_v=d_v$, so $2P=a(T)$ still holds. Apply \cref{thm:gap} to $H+F$ to get
\[
                \max_v(d_v-d'_v)\le 2P-a(T')=a(T)-a(T').
\]
For the last inequality use \cref{cl:rowbound} with $T'$. Old edges give nonpositive summands because their derivatives have not changed. Differentiating in the label of a new edge $ij$ leaves, up to sign, $t^{c_e}$ times the old Pfaffian after deleting $v,i,j$. All other new edges still have label zero. Thus this column contributes at most $s_e$ by the first equality in the corollary. Summing proves the bound and hence the test for simultaneous insertions.

Signed costs cause no difficulty. Adding the same large integer $L$ to every old and new cost raises $d_v,d'_v$ by $rL$, every length by $(2r+1)L$ and $\tau_{ij}$ by $L$. A matching after three deletions has $r-1$ edges, so both maxima in the formula for $\tau_{ij}$ also rise by $L$. The edge tests and all terms in the chain of inequalities are unchanged.
\end{proof}

For the edges of $T$ we can even choose \emph{distinct} witnessing deletions. In \cref{cl:rowbound} the left side is zero and every summand is nonpositive, so each must vanish. Thus for each $e=ij$ the deletion $v=\pi(e)$ satisfies $d_v=c_e+p_{vij}=c_e+d_{vij}$.

It matters that we test all deletions. Take the cycle $z,1,2,3,4,z$ with all costs one. After deleting $z$ the only perfect matching is $\{12,34\}$. Adding either $13$ or $24$ alone at cost zero leaves its cost optimal. Adding both lowers the optimum to zero. The first insertion already helps a different deletion. After deleting $2$, the edges $13$ and $4z$ cost one in total.

\clearpage
\subsection{Checking an optimum in ordinary logspace}\label{sec:verify}

The tree equality alone can fail as a test for a proposed list of costs. Take two zero-cost triangles sharing just $z$, and add a parallel edge of cost one opposite $z$ in one triangle. Set $p_z=1$ and all other $p_v=0$. Each number is attainable. A minimum spanning tree uses one zero-length edge per outer pair and two unit edges at $z$, so $a(T)=2P=2$. Yet $d_z=0$. The two outer pairs form even components of $H_{<1}$. This is the obstruction our verifier checks for.

\begin{corollary}\label{cor:verify}
Within the bounds of \cref{thm:main}, the algorithm can also output an $O(n\log n)$-bit certificate for its answer. Given the graph, the answer and the certificate on read-only tapes, a deterministic verifier uses $O(\log n)$ ordinary work bits and polynomial time.
\end{corollary}
\begin{proof}
We certify a lower bound by counting components. For the padded graph $H$ of \cref{sec:word} the certificate gives one integer $p_v$ in $[0,rA_0]$ per vertex. Form $a_e=c_e+p_i+p_j$ and $P=\sum_v p_v$. For each integer $k$ from one to $(2r+1)A_0$ let $m_k$ be the number of components of $H_{<k}$. Check that every component has odd size and that
\[
                         \sum_k(m_k-1)=2P .
\]
For a perfect matching $M$ of $H-v$, every component except the one containing $v$ must have an edge of $M$ leaving it, by parity. Each such edge has length at least $k$ and serves at most two components. Hence
\[
   c(M)+P-p_v=\sum_{e\in M}a_e
       =\sum_k|\{e\in M:a_e\ge k\}|
       \ \ge\ \frac12\sum_k(m_k-1)=P .
\]
Thus $p_v$ is a lower bound for every deletion, regardless of how the integers were obtained. Check each reported edge against the input and count the occurrences of each vertex by repeated scans. For a perfect matching require every vertex to occur exactly once. Such a matching of cost $p_z$ proves optimality. For an infeasibility report require $p_z\ge A_0$.

For completeness, use the orders at a passing assignment in \cref{lem:value}. They equal the true costs. By \cref{cl:components}, exactly $m_k-1$ tree edges have length at least $k$, so the sum in the test is $a(T)=2P$. To see oddness, recall the two lists in \cref{cl:upper}. For each $v$, their sums are now equal. The sorted entries agree one by one by \cref{cl:lists} and its proof. If a component of size $2j$ existed, choose $v$ inside it. At most $j-1$ short matching edges and $j-1$ short pairs of tree edges fit there. This falls short of the $2j-1$ short tree edges by one. No other component can exceed its own bound, contradicting equality of the counts.

After search, run the value procedure again and output the orders one at a time before restoring its tape. The verifier recomputes lengths as needed. It uses Reingold's logspace connectivity algorithm~\cite{Reingold} to count the vertices connected to each vertex and includes only the least vertex of each component in $m_k$. All counters have logarithmic size.

For signed costs undo the uniform shift as in \cref{lem:reduce}. For maximum cardinality, check that the supplied edges form a matching $M$ and that $\Gamma_0(n-2|M|)+c(M)=p_z$, using the shifted costs in that lemma. This is the cost of its perfect extension, so checking the extension requires no extra certificate. Check the reported size and original cost by scanning the answer. Trivial inputs settled by parity or emptiness need no certificate.
\end{proof}

\clearpage
\subsection{Undirected distances with negative edges}\label{sec:paths}

The directed distance algorithm of Chakraborty et al.~\cite[Theorem 4.1]{CDS} does not apply directly. Replacing one negative edge by opposite arcs creates a negative cycle. An undirected cycle of length two requires two distinct edges.

\begin{corollary}\label{cor:paths}
Given a source $s$ in a graph as in \cref{thm:main}, we can detect whether there is a negative cycle anywhere in the graph. If there is none, we can output the minimum cost of a simple path from $s$ to each vertex, with infinity for unreachable vertices. The time and space bounds are those of \cref{thm:main}.
\end{corollary}
\begin{proof}
Add a leaf to the split graph of Gabow and Sankowski~\cite[Section 10, Lemmas 44--45]{GS} so that one assignment of labels gives both the cycle test and all distances. Our costs are a constant minus their matching weights.

If at least $n$ edges are negative, they contain a cycle, so report that a negative cycle exists. Otherwise make two copies $u_1,u_2$ of each vertex $u$ and join them at cost zero.
\begin{itemize}
\item For $e=uv$ with $c_e\ge0$, join each copy of $u$ to each copy of $v$ at cost $c_e$.
\item For $e=uv$ with $c_e<0$, add two vertices $x_e,y_e$ joined at cost $-c_e$. Join $x_e$ to both copies of $u$ and $y_e$ to both copies of $v$ at cost zero.
\end{itemize}
Add a vertex $z$ adjacent only to $s_1$ at cost zero. Put $K_-=\sum_{e:c_e<0}(-c_e)$.

First delete $z$. Pairing all copies with their twins and taking every $x_ey_e$ costs $K_-$. Project any perfect matching to the original edges. For $c_e\ge0$, count each selected copy of $e$. For $c_e<0$, omitting $x_ey_e$ forces $x_e,y_e$ to match to copies of the two endpoints. Count $e$ once, reducing the cost by $-c_e$. Thus the matching costs $K_-$ plus the projected cost.

Every projected degree is zero or two, so we obtain cycles and possibly doubled nonnegative edges. Conversely, any simple cycle lifts by assigning its two incidences at each vertex to different copies and pairing unused vertices as before. The optimum after deleting $z$ is therefore below $K_-$ exactly when a negative cycle exists.

Now assume there is no negative cycle and delete $t_2$ for $t\ne s$. The edge $zs_1$ is forced. The projection has degree one at $s,t$ and degree zero or two elsewhere. It consists of a simple $s$--$t$ path together with cycles and doubled edges of nonnegative cost. Conversely any such path lifts to a perfect matching by the same assignment of incidences. Thus the optimum is $K_-+\dist(s,t)$, with infeasibility for an unreachable $t$. Output zero at $s$.

The odd graph has at most $4n-1$ vertices. Each copy of $u$ has degree at most $2\deg_G(u)+2$, and the remaining vertices have degree at most three. Thus the odd graph $H$ satisfies $D(H)=O(n+D(G))$. Add the expensive cycle of \cref{sec:word}, using cost $4n\max_e|c_e|+1$ with maximum zero for an empty edge set. Any matching without cycle edges costs less than this. Count the edge $zs_1$ in the digit width at $z$. The proof of \cref{lem:roots} uses only the block codes and the nonvanishing guaranteed by the cycle. Thus the procedure of \cref{lem:value} still gives a passing assignment. If $p_z<K_-$, report that a negative cycle exists. Otherwise read the orders at $t_2$ one by one. Output infinity at or above the cycle cost and $p_{t_2}-K_-$ below it. Restore the tape after the last output. All entries and degrees are generated by input scans in logarithmic space.
\end{proof}

\clearpage
\section{Open problems}\label{sec:open}

\paragraph{Can we use linear catalytic space on sparse graphs?}
On a graph with $O(n)$ edges, search and value together use $O(n)$ catalytic bits apart from the arithmetic. The three vectors in \cref{tab:space} use $3m_0b_*$ bits, where $m_0=n+1$ for the reduced graph. Can we reduce $b_*$ to a constant while keeping the formula depth $O(\log n)$? Each reduction may multiply the depth by a constant. If the number of reductions grows with $n$, the proof of \cref{thm:product} no longer bounds the depth by a fixed multiple of $\log n$.

\paragraph{How much space do dense graphs require?}
When $G$ has $\Theta(n^2)$ edges, our algorithm uses $O(n\log n)$ catalytic bits. On the complete graph, recording an incident edge at each vertex already takes $\Theta(n\log n)$ bits. This count applies to our representation. Could an algorithm output the matching one edge at a time using $o(n\log n)$ catalytic bits and $O(\log n)$ clean bits in polynomial time? Or does some family of dense graphs require $\Omega(n\log n)$ catalytic bits?

\paragraph{Can we handle arbitrary binary costs?}
An edge cost with $b$ bits can have magnitude $2^b-1$. Both the bound on the number of improvements in \cref{lem:value} and the interpolation in \cref{sec:walk} depend on the magnitude of the costs. Even with the faster convergence in \cref{rem:rate}, scanning the possible exponents in the Pfaffian can take exponential time in $b$. If the entire input has $s$ bits, can we solve both problems in \cref{thm:main} in time polynomial in $s$ with $O(\log s)$ clean bits and a catalytic tape of length polynomial in $s$?

\paragraph{Can we make the isolation step stable?}
The optimum value is independent of the initial tape, but the matching in \cref{ex:unstable} depends on it. Can we return the same optimum matching for every initial tape while retaining the time and space bounds of \cref{thm:main}?

\end{document}